\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX\usepackage[utf8]{inputenc}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{booktabs,array,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
 bookmarksnumbered=true,pdflang={en},
 pdftitle={Supercongruences for products of linear forms and Straub's multivariate conjectures},
  pdfauthor={Santiago Pineda Montoya},pdfkeywords={Supercongruences, multinomial coefficients, contingency tables, rational generating functions}]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{introproposition}[introtheorem]{Proposition}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\vp}{v_p}
\newcommand{\aaV}{\boldsymbol a}
\newcommand{\bbV}{\boldsymbol b}
\newcommand{\nnV}{\boldsymbol n}
\newcommand{\xx}{\boldsymbol x}
\newcommand{\TT}{\mathcal T}
\newcommand{\RR}{\mathcal R}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\CT}{CT}
\theoremstyle{definition}

\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\begin{document}

\title[Supercongruences for products of linear forms]{Supercongruences for products of linear forms and Straub's multivariate conjectures}
\author{Santiago Pineda Montoya}
\address{Independent Researcher, Medell\'in, Colombia}
\date{December 27, 2026}
\begin{abstract}
We prove Straub's Conjecture~3.8 for the Askey--Gasper coefficients
in every direction. For products
of linear forms with coefficients in $\{0,1,-1\}$, scaling both
the powers of the factors and the coefficient indices by $p^r$
and $p^{r-1}$ gives congruent coefficients modulo $p^{3r}$ for
$p\ge5$ and $r\ge1$. Cancellation on four cells of a contingency
table yields the result and sharp variants at $2$ and $3$.
Over valued extensions of $\mathbb Q_p$, we classify unchanged
weights by tests on entries and rectangles. At two, a nontrivial
root of the dilogarithm permits a rectangle with exactly one
nonunit. Combining a diagonal congruence with Cartier
extraction and the singular-point relation recovers Eriksson's
all-direction result for Straub's Conjecture~3.10.
In every dimension $d\ge5$, the parameter $(d-1)^{d-1}$ in
Straub's Remark~3.11 fails even the quadratic congruence.
For generalized Franel numbers we determine the valuations of
differences between two exponents of prescribed parity. This
recovers Wiesner's odd-prime formula and gives the exact range
of the proposed binary formula, including the value at its
transition point.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
{\small\tableofcontents}

\section{Introduction}\label{sec:intro}
A single diagonal of a rational function can have several
representations. An arithmetic property of that diagonal need not
explain the behavior of the other coefficients. This distinction
arises for the integers $G(a,b,c)$ defined by
\begin{equation}\label{eq:G}
 \frac{1}{1-x-y-z+4xyz}
   =\sum_{a,b,c\ge0}G(a,b,c)x^a y^b z^c.
\end{equation}
The study of their positivity goes back to Askey and Gasper~\cite{AG}
and to Gillis, Reznick and Zeilberger~\cite{GRZ}. Two especially
simple sections are
\begin{equation}\label{eq:two-sections}
 G(a,b,0)=\binom{a+b}{a},\qquad
 G(n,n,n)=\sum_{k=0}^n\binom nk^3 .
\end{equation}
The first equality follows by setting $z=0$ and expanding
$(1-x-y)^{-1}$. We give a direct derivation of the second, the
Franel number identity, in Section~\ref{sec:diagonal}.

Straub~\cite[p.~1995, Example~3.7 and Conjecture~3.8]{Straub}
asked whether the congruence modulo $p^{3r}$ holds throughout the
three-dimensional array~\eqref{eq:G}. We use
$\N=\{0,1,2,\ldots\}$ and $G(q\nnV)=G(qa,qb,qc)$ for
$\nnV=(a,b,c)\in\N^3$.

\begin{introtheorem}[Askey--Gasper coefficients]\label{th:G}
Let $p$ be a prime, $r\ge1$ an integer and $\nnV\in\N^3$. Then
\begin{equation}\label{eq:G-main}
 G(p^r\nnV)\equiv G(p^{r-1}\nnV)\pmod{p^{g_p(r)}},
 \qquad
 g_p(r)=
 \begin{cases}
    3r   & p\ge5,\\
    3r-1 & p=3,\\
    3r-2 & p=2.
 \end{cases}
\end{equation}
\end{introtheorem}

The case $p\ge5$ proves Straub's conjecture.
The deduction from Theorem~\ref{th:general} is given in
Section~\ref{sec:mac}. The proof goes through
a coefficient problem in which the exponents of the factors and
the exponents of the variables can vary independently.

\subsection{Products of linear forms}\label{sec:statement}
Let $u,v\ge1$ and write $A=(\alpha_{ij})\in\{0,1,-1\}^{u\times v}$.
For $\aaV\in\N^u$, $\bbV\in\N^v$, put
$|\aaV|=\sum_i a_i$, $|\bbV|=\sum_j b_j$ and
$\xx^{\bbV}=\prod_j x_j^{b_j}$. Define
\begin{equation}\label{eq:C}
 C_A(\aaV,\bbV)=[\xx^{\bbV}]\prod_{i=1}^u
       \left(\sum_{j=1}^v\alpha_{ij}x_j\right)^{a_i}.
\end{equation}
The zeroth power of every form is $1$, including the zero form.
If $|\aaV|\ne|\bbV|$ the coefficient vanishes by homogeneity.
We therefore assume $|\aaV|=|\bbV|$ and call these vectors the
row and column margins.

\begin{introtheorem}[Rectangular matrices]\label{th:general}
For every $A,\aaV,\bbV$ as above, every prime $p$ and every integer
$r\ge1$,
\begin{equation}\label{eq:general}
 \begin{aligned}
 C_A(p^r\aaV,p^r\bbV)
    &\equiv C_A(p^{r-1}\aaV,p^{r-1}\bbV)\pmod{p^{e_p(r)}},\\
 e_p(r)&=
 \begin{cases}
   3r & p\ge5,\\
   3r-1 & p=3,\\
   \max(1,3r-3) & p=2 .
 \end{cases}
 \end{aligned}
\end{equation}
At $p=2$ one may use the exponent $3r-2$ if either
\begin{enumerate}
 \item[\rm(i)] $A$ has entries in $\{0,1\}$, or
 \item[\rm(ii)] $A$ is square and symmetric, all its diagonal
 entries are equal, and $\aaV=\bbV$.
\end{enumerate}
\end{introtheorem}

For a square $A$ of order $u$ put
$X=\diag(x_1,\dots,x_u)$ and
$D_A(\nnV)=[\xx^{\nnV}]\det(I-AX)^{-1}$.
The constant term of the determinant is $1$, so its reciprocal
exists as a formal power series.

\begin{introcorollary}[Determinantal coefficients]\label{cor:mac}
For each such $A$ and $\nnV\in\N^u$,
\[
 D_A(p^r\nnV)\equiv D_A(p^{r-1}\nnV)\pmod{p^{e_p(r)}}.
\]
When $A$ satisfies either hypothesis in Theorem~\ref{th:general},
one may again use $3r-2$ at $2$.
\end{introcorollary}

We use $\vp(p)=1$, $\vp(0)=+\infty$. Sharpness for the whole class
is witnessed by matrices of order two.

\begin{introproposition}[Sharpness]\label{prop:optimal}
For each $r\ge1$ and $p\in\{2,3,5\}$ one can take
$\aaV=\bbV=(1,1)$ and a matrix $A$ in~\eqref{eq:general} for which the
valuation of the difference is exactly $e_p(r)$. For $p=5$ the
exponent $3r$ is also attained on the face $c=0$ of~\eqref{eq:G} at
every $r$.
\end{introproposition}

Thus $p=5$ already prevents any uniform increase of the exponent for
$p\ge5$. We make no claim about the largest possible exponent for each
individual prime greater than $5$.

\subsection{Extensions of the coefficient argument}
For a matrix $A$ over the ring of integers of a finite
unramified extension of $\mathbb Q_p$, write $A^{[p]}=(\alpha_{ij}^p)$. The congruence
\[
 C_A(p^r\aaV,p^r\bbV)
 \equiv C_{A^{[p]}}(p^{r-1}\aaV,p^{r-1}\bbV)
                  \pmod{p^{3r-v_p(12)}}
\]
at a given height holds for every pair of margins if and only if
it holds for the margins supported with value one on two rows
and two columns. Theorem~\ref{th:weighted} measures the loss
when this fails by a limit of reciprocal-square sums.
Corollary~\ref{cor:rigid} classifies the integer matrices that allow
the same weights at both scales for a fixed odd prime.

\begin{introtheorem}[Tests for unchanged weights]\label{intro:untwisted}
Let $K$ extend $\mathbb Q_p$ with a real-valued nonarchimedean
valuation extending $v_p$. Let $A$ be a matrix over its valuation
ring and $h(r)=3r-v_p(12)$. At $p=2$ one can instead
take $h(r)=\max(1,3r-3)$. Then
\[
 v_p\!\left(C_A(p^r\aaV,p^r\bbV)-
       C_A(p^{r-1}\aaV,p^{r-1}\bbV)\right)\ge h(r)
\]
for all margins and all $r\ge1$ if and only if this holds for
all $r\ge1$ on the margins with a single one on each side and
on those with two ones on each side, all other entries being zero.
\end{introtheorem}
The explicit conditions and proof are in
Theorem~\ref{th:untwisted}. For example, over $\mathbb Z_2$ a
rectangle with exactly one nonzero nonunit and three unit entries
can pass all tests. The ratio of its two opposite products, with
the nonunit in the numerator, must equal the unique nonzero root
of $\operatorname{Li}_2$ in $4\mathbb Z_2$. The proof needs
cancellation between terms of different binary valuations.

The diagonal in~\eqref{eq:two-sections} also suggests varying the
exponent of the binomial coefficient. At $p^q-1$ the block argument
leads to exact valuations in Theorem~\ref{th:franel}. In particular
it recovers the odd-prime formula of Wiesner~\cite{Wiesner} and
specifies the full range of the proposed binary formula.
Theorem~\ref{th:franel-three} calculates the residue of every
normalized odd-exponent difference modulo eight. We discuss
the public records of the two special cases in Section~\ref{sec:wiesner}.

A separate argument in Section~\ref{sec:az} treats the four-variable
series in Straub's Conjecture~3.10. Theorem~\ref{th:az-tests}
reduces the all-direction question for a family of rational
functions to tests at three indices at every scale.
Theorem~\ref{th:az} applies this reduction to the
Almkvist--Zudilin coefficients. Eriksson's working paper
\cite{Eriksson} gives the same all-direction conclusion and uses
the singular point to recover the missing direction. We make
no priority claim for that result or for that mechanism. Theorem~\ref{th:all-dim}
excludes every $d\ge5$ for the natural family in Straub's
Remark~3.11. A finite sieve proves the assertion up to ten
million. Divisibility by $d!$ and a small prime chosen in terms of
$d$ handle every larger dimension.

\subsection{Method and relation to earlier work}\label{sec:road}
Scalar digit congruences and logarithmic columns for the fifteen
sporadic sequences are treated in~\cite{PMGL}. Here coincident
scalar sequences, including the Franel and Almkvist--Zudilin
diagonals, serve as specializations or inputs. The additional variables here are the independent row and column
margins in~\eqref{eq:C}. We use no theorem
about logarithmic columns in the proof.

The determinantal representation in Straub's Example~3.7 and
MacMahon's Master Theorem~\cite{Mac} give the reduction from
Theorem~\ref{th:G} to Theorem~\ref{th:general}. Straub's proof of
supercongruences for a family of other rational functions uses
Jacobsthal's binomial congruence and harmonic sums
\cite[Lemmas~5.1 and 5.2]{Straub}. We use these ingredients for
products of row forms. The difficulty is to preserve divisibility
when there are many ways of distributing the powers among the
variables.

For example, the $2\times2$ all-ones matrix, with both margins
$(1,1)$ scaled by $5$, gives the terms $\binom5t^2$ for $0\le t\le5$.
Each term with $1\le t\le4$ has valuation only two. Their sum is
$25+100+100+25=250$, of valuation three. The other two terms give
the coefficient at scale one. In higher dimensions such sums arise
inside a larger table, often with a nontrivial common power of the
prime in addition to the two visible powers.

Section~\ref{sec:mac} gives the determinant argument.
Section~\ref{sec:tab} counts carries by rows and columns at the same
time. The terms that still need cancellation vary on a rectangle of
four cells. Section~\ref{sec:fib} proves a bound for the sum over each
rectangle measured from the \emph{actual} minimum valuation.
Section~\ref{sec:odd} compares the remaining terms at consecutive
scales and proves the odd-prime case. Section~\ref{sec:two} treats
the behavior of signs at $2$. Section~\ref{sec:opt} proves
Proposition~\ref{prop:optimal}. Sections~\ref{sec:weights}
and~\ref{sec:wiesner} develop the weighted and exponent variants.
Appendix~\ref{sec:tests} gives
independent arithmetic checks.

\subsection*{Proof strategy and dependencies}
The cancellation for rectangular matrices gives two applications.
In three variables a determinant represents the whole array.
In four variables the rectangular argument first supplies a diagonal
congruence. A separate Cartier argument then treats mixed indices.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
 n/.style={draw=black!60,align=center,font=\small,inner sep=3pt,
           text width=4.1cm,minimum height=1.2cm},
 e/.style={n,draw=citeblue,dashed},m/.style={n,fill=black!7},
 arr/.style={-{Stealth[length=1.7mm]},thin}]
\node[n] (carry) at (0,0) {Carries and rectangles\\
                            Sections~\ref{sec:tab}--\ref{sec:fib}};
\node[n] (division) at (4.95,0) {Divisible tables\\
                                    Sections~\ref{sec:odd}--\ref{sec:two}};
\node[m] (rect) at (9.9,0) {Rectangular theorem\\Theorem~\ref{th:general}};
\node[e] (mac) at (0,-1.95) {MacMahon's identity\\\cite{Mac,Straub}};
\node[m] (ag) at (4.95,-1.95) {Askey--Gasper array\\Theorem~\ref{th:G}};
\node[n] (diag) at (9.9,-1.95) {Diagonal congruence\\\cite{AO,GorAZ}};
\node[n] (tests) at (4.95,-3.9) {Cartier tests and\\singular-point relation};
\node[m] (az) at (9.9,-3.9) {Four-variable array\\Theorem~\ref{th:az}};
\draw[arr] (carry) -- (division);
\draw[arr] (division) -- (rect);
\draw[arr] (mac) -- (ag);
\draw[arr] (rect.south west) -- (ag.north east);
\draw[arr] (rect) -- (diag);
\draw[arr] (diag) -- (az);
\draw[arr] (tests) -- (az);
\end{tikzpicture}
\caption{The two array arguments. The diagonal congruence also follows
from Alinquant and Osburn's theorem. Eriksson~\cite{Eriksson} gives
the four-variable result and uses the singular-point relation.}
\end{figure}

The higher-dimensional exclusion uses a different argument.
A first-height sieve covers $5\le d\le10^7$. For larger $d$
the divisibility of an ordered partition count by $d!$ reduces the
diagonal to powers of one scalar. A small prime avoiding $d-1$
then gives a contradiction at a height chosen from $v_p(d!)$.
This proves the assertion for the distinguished choice in
Remark~3.11 of~\cite{Straub}. The existence question for arbitrary
nonzero integer parameters is treated separately.

\section{From linear forms to the Askey--Gasper series}\label{sec:mac}

\subsection{The coefficient identity}
We recall the form of MacMahon's Master Theorem in
\cite[Theorem~4.1]{Straub}. The proof records the convention for
the side on which $X$ acts.

\begin{lemma}\label{lem:mac}
For a square matrix $A$ with integer entries,
\begin{equation}\label{eq:mac}
 \frac{1}{\det(I-AX)}
   =\sum_{\nnV\in\N^u} C_A(\nnV,\nnV)\xx^{\nnV}.
\end{equation}
\end{lemma}
\begin{proof}
Work first over the rationals and set $B=AX$. Differentiating the
determinant with an auxiliary variable $z$ gives
\[
 -\frac{d}{dz}\log\det(I-zB)
  =\tr\big((I-zB)^{-1}B\big)
  =\sum_{k\ge1}z^{k-1}\tr(B^k).
\]
The constant term of the logarithm is zero. Integrating and setting
$z=1$ is valid degree by degree since $\tr(B^k)$ has degree $k$.
Exponentiation yields
\begin{equation}\label{eq:cycles}
 \frac1{\det(I-B)}
 =\exp\left(\sum_{k\ge1}\frac{\tr(B^k)}k\right)
 =\sum_{m\ge0}\frac1{m!}\sum_{\pi\in\mathfrak S_m}
      \prod_{\gamma\text{ cycle of }\pi}\tr(B^{|\gamma|}).
\end{equation}
Indeed, selecting $m_k$ factors of length $k$ in the exponential
gives the denominator $\prod_k k^{m_k}m_k!$. For
$m=\sum_k k m_k$ there are $m!/\prod_k k^{m_k}m_k!$ permutations of
this cycle type, since cyclic rotation and reordering cycles of equal
length leave the permutation unchanged.

Expanding each trace amounts to assigning a color
$c(\ell)\in\{1,\ldots,u\}$ to each letter. The weight is
\[
 \prod_{\ell=1}^m
       \alpha_{c(\ell),c(\pi(\ell))}x_{c(\pi(\ell))}.
\]
For $\xx^{\nnV}$ one must have $m=|\nnV|$ and precisely $n_i$
letters of color $i$. There are $m!/\prod_i n_i!$ such colorings.
For a fixed coloring, prescribe the target color of every letter,
using color $j$ exactly $n_j$ times. Each prescription is realized
by $\prod_j n_j!$ permutations, by choosing bijections onto the
letters of each target color. The sum of the products of the
$\alpha_{ij}$ over all prescriptions is exactly the coefficient in
\eqref{eq:C} with both margins $\nnV$. The two counting factors
cancel $m!$ in~\eqref{eq:cycles}, proving~\eqref{eq:mac}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:mac} from Theorem~\ref{th:general}]
Use~\eqref{eq:mac} at the two indices $p^r\nnV$ and $p^{r-1}\nnV$.
At each scale the row and column margins coincide, so all applicable
bounds in Theorem~\ref{th:general} carry over.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:G} from Corollary~\ref{cor:mac}]
As in \cite[Example~3.7]{Straub}, consider the matrix
\[
 S=\begin{pmatrix}1&-1&-1\\-1&1&-1\\-1&-1&1\end{pmatrix}
   =2I-\boldsymbol 1\boldsymbol 1^{\mathsf T},
 \qquad \boldsymbol 1=(1,1,1)^{\mathsf T}.
\]
It acts as multiplication by $-1$ on $\boldsymbol 1$ and by $2$
on its orthogonal complement. Hence $\det S=-4$. Each principal
minor of order two is $1-(-1)^2=0$. Expanding the determinant by
choosing for each column either the identity column or the column
of $-SX$ gives
\[
 \det(I-SX)
  =\sum_{J\subseteq\{1,2,3\}}(-1)^{|J|}\det(S_{J,J})\prod_{j\in J}x_j
  =1-x_1-x_2-x_3+4x_1x_2x_3.
\]
Consequently $G(\nnV)=D_S(\nnV)$. At $2$ the matrix $S$ satisfies
condition~{\rm(ii)} of Theorem~\ref{th:general}, which gives
$g_2(r)=3r-2$. For odd primes $g_p(r)=e_p(r)$.
\end{proof}

\subsection{A check on the diagonal}\label{sec:diagonal}
Here is a direct proof of the second equality in~\eqref{eq:two-sections}.
Write $\CT_x$ for the coefficient of $x^0$ and introduce $s,t$.
First take the coefficient of $z^n$ in~\eqref{eq:G}, then replace
$y$ by $s/x$. Extracting $\CT_x$ forces the two exponents to agree.
Thus
\[
 G(n,n,n)=[s^n]\CT_x
      \frac{(1-4s)^n}{(1-x-s/x)^{n+1}}.
\]
To generate the index $n$ before extracting $[s^n]$, put $U=1-(1-4s)t$.
The geometric expansion gives
\begin{align*}
 \sum_{n\ge0}t^n\CT_x\frac{(1-4s)^n}{(1-x-s/x)^{n+1}}
 &=\CT_x\frac1{U-x-s/x}
 =\sum_{j\ge0}\binom{2j}{j}\frac{s^j}{U^{2j+1}}\\
 &=\frac1{\sqrt{U^2-4s}}
 =\frac{1}{\sqrt{1-4s}}\,
   \frac{1}{\sqrt{(1-t)^2-4st^2}}.
\end{align*}
The constant term of $(x+s/x)^{2j}$ is $\binom{2j}{j}s^j$ and the
odd powers have constant term zero. In particular each coefficient
in $s,t$ uses only finitely many terms. The square roots have
constant term one. The last factor expands as
\[
 \sum_{k\ge0}\binom{2k}{k}\frac{s^kt^{2k}}{(1-t)^{2k+1}}.
\]
Since $[t^{n-2k}](1-t)^{-2k-1}=\binom n{2k}$, extracting $s^nt^n$
gives
\begin{equation}\label{eq:diag-sum}
 G(n,n,n)=\sum_{k=0}^{\lfloor n/2\rfloor}
   \binom{n}{2k}\binom{2k}{k}\binom{2n-2k}{n-k}.
\end{equation}
The same sum is $[X^nY^n](1+X)^n(1+Y)^n(X+Y)^n$. Indeed, in
$(1+X+Y+XY)^n$ the required total degree $n$ forces equally many
choices of $1$ and $XY$, say $k$ of each. The other $n-2k$ factors
contribute $X+Y$, leaving the last binomial in~\eqref{eq:diag-sum}.
Expanding $(X+Y)^n$ first instead gives
$\sum_{j=0}^n\binom nj\binom n{n-j}\binom nj$, as asserted.

\subsection{Scope of the determinant argument}\label{sec:scope}
The restriction on the entries of $A$ matters in the arithmetic
argument below. For instance, the coefficient of $x_1x_2x_3x_4$
in the denominator of Straub's Conjecture~3.10~\cite{Straub} is
$27$. In a representation $\det(I-AX)$ with four rows this
coefficient would equal $\det A$. Each row of a $4\times4$ matrix
over $\{0,1,-1\}$ has Euclidean norm at most $2$. Hadamard's
inequality gives $|\det A|\le2^4=16$. This rules out a direct
application of Corollary~\ref{cor:mac} through such a determinant.

\section{Tables and factorial valuations}\label{sec:tab}

\subsection{The multinomial expansion}
Fix $A,\aaV,\bbV$ as in Theorem~\ref{th:general} and a prime $p$.
For $r\ge0$ put $R_i=p^ra_i$, $B_j=p^rb_j$. Let $\TT_r$ be the
set of $u\times v$ tables $T=(t_{ij})$ over $\N$ satisfying
\[
 \sum_j t_{ij}=R_i,\qquad \sum_i t_{ij}=B_j,\qquad
 t_{ij}=0\ \text{whenever }\alpha_{ij}=0 .
\]
Choosing $t_{ij}$ copies of $\alpha_{ij}x_j$ in row $i$ gives a
multinomial coefficient. Requiring the total exponent of $x_j$ to be
$B_j$ gives the column constraint. Hence
\begin{align}
 C_A(p^r\aaV,p^r\bbV)&=\sum_{T\in\TT_r}\sigma_A(T)W_r(T),
 \label{eq:transport}\\
 W_r(T)&=\frac{\prod_iR_i!}{\prod_{i,j}t_{ij}!},\qquad
 \sigma_A(T)=\prod_{\alpha_{ij}\ne0}\alpha_{ij}^{t_{ij}}.
 \label{eq:weight-def}
\end{align}
The convention $0!=1$ takes care of zero margins. Each weight is a
positive integer. If the constraints are inconsistent the sum is
empty. We call $T$ \emph{primitive} if some entry is prime to $p$.
For $r\ge1$ the nonprimitive tables are exactly $pT'$ with
$T'\in\TT_{r-1}$.

\subsection{Two ways to count carries}
Replacing row multinomials by column multinomials would introduce
the factor $\prod_i R_i!/\prod_j B_j!$, which can have negative
valuation. We instead use the column margins to bound individual
terms in Legendre's formula for the \emph{row} weight.

\begin{lemma}[Carries at each level]\label{lem:carry}
For $k\ge1$ put
\[
 c_k(T)=\sum_i\left\lfloor\frac{R_i}{p^k}\right\rfloor
        -\sum_{i,j}\left\lfloor\frac{t_{ij}}{p^k}\right\rfloor .
\]
Then $c_k(T)\ge0$ and $\vp(W_r(T))=\sum_{k\ge1}c_k(T)$. If
$1\le k\le r$, then $c_k(T)$ is at least the number of rows
containing an entry indivisible by $p^k$. It is also at least the
corresponding number of columns.
\end{lemma}
\begin{proof}
For every $m\in\N$,
$\vp(m!)=\sum_{k\ge1}\lfloor m/p^k\rfloor$, by counting one
factor of $p$ for every multiple of each $p^k$. Insert this identity
into~\eqref{eq:weight-def}. The floor of a sum dominates the sum of
the floors in each row, so every $c_k(T)$ is nonnegative.

Write $[t]_k$ for the least nonnegative residue of $t$ modulo $p^k$.
For $k\le r$ each $R_i$ is divisible by $p^k$. Substituting
$t_{ij}=p^k\lfloor t_{ij}/p^k\rfloor+[t_{ij}]_k$ gives
\begin{equation}\label{eq:ck}
 c_k(T)=p^{-k}\sum_{i,j}[t_{ij}]_k .
\end{equation}
Each row sum of the residues is a multiple of $p^k$, and so is
each column sum since $p^k\mid B_j$. A nonzero such sum is at least
$p^k$. Grouping~\eqref{eq:ck} first by rows and then by columns gives
both lower bounds.
\end{proof}

\subsection{Where the small valuations occur}
For $r\ge1$ let
\[
 s=\min\bigl(\{r\}\cup\{\vp(t_{ij})\colon 1\le i\le u,\ 1\le j\le v\}\bigr).
\]
In particular $s=r$ for the zero table. If $s<r$, call a row or
column \emph{active} if it contains an entry of valuation $s$.
After division by $p^s$ an active row sums to zero modulo $p$ and
contains a unit. It must contain at least two units, since a single
nonzero residue cannot sum to zero. The same argument applies to
columns. Thus there are at least two active rows and two active
columns.

\begin{lemma}[The minimum rectangle]\label{lem:min}
Suppose $s<r$.
\begin{enumerate}
 \item[\rm(i)] If at least three rows or at least three columns
 are active, then $\vp(W_r(T))\ge3(r-s)$.
 \item[\rm(ii)] Otherwise there are two active rows and two active
 columns. The entries of valuation $s$ are exactly their four
 intersections, a rectangle $\RR$. Put
 \begin{equation}\label{eq:d}
 d=\min\bigl(\{r\}\cup\{\vp(t_{ij})\colon(i,j)\notin\RR\}\bigr).
 \end{equation}
 Then $s<d\le r$ and
 \begin{equation}\label{eq:Wrect}
 \vp(W_r(T))\ge2(d-s)+3(r-d)=3r-d-2s .
 \end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
For $s<k\le r$ every active row or column retains a nonzero
residue modulo $p^k$. In case~{\rm(i)} use $c_k(T)\ge3$ at all
$r-s$ levels and drop the nonnegative contributions at the other
levels.

In the remaining case each of the two active rows needs at least
two entries of valuation $s$, all in the two active columns. This
forces all four intersections and excludes any other entry of
valuation $s$. For $s<k\le d$ use $c_k(T)\ge2$. If $d<r$ then an
exterior entry of valuation $d$ exists. It lies in a third row or
a third column and contributes a nonzero residue for every
$d<k\le r$. At those levels $c_k(T)\ge3$. Summing gives
\eqref{eq:Wrect}, also when $d=r$ and the second level range is
empty.
\end{proof}

\begin{example}\label{ex:carry}
At $p=5$, $r=2$ consider the table with all margins $25$,
\[
 T=\begin{pmatrix}1&19&5\\24&1&0\\0&5&20\end{pmatrix}.
\]
The upper left rectangle has $s=0$ and the exterior has $d=1$.
The residues modulo $5$ sum to $1+4+4+1=10$, and those modulo $25$
sum to $75$. Thus $c_1=2$, $c_2=3$ and $c_k=0$ for $k\ge3$.
The valuation is exactly $5=3r-d$. The next section supplies the
remaining factor of $5$ after summation.
\end{example}

\section{Cancellation on a rectangle of units}\label{sec:fib}

All congruences between fractions with denominators prime to $p$
are interpreted in $\Zp$. Set
\[
 \eta_p=\begin{cases}0 & p\ge5,\\1 & p=2,3.\end{cases}
\]
The quantity $\eta_p$ measures the potential loss of one power of
$p$ in a sum of reciprocal squares.

\subsection{Harmonic sums on complete blocks}
\begin{lemma}\label{lem:arm}
Let $\eps\in\{1,-1\}$, $h\ge1$ and $k\in\Z$. Then
\begin{equation}\label{eq:arm}
 \sum_{\substack{kp^h<t<(k+1)p^h\\p\nmid t}}
       \frac{\eps^t}{t^2}\equiv0\pmod{p^{h-\eta_p}} .
\end{equation}
\end{lemma}

\begin{proof}
Writing $t=kp^h+j$ produces a common sign $\eps^{kp^h}$ and
$t^{-2}\equiv j^{-2}\pmod{p^h}$. It suffices to consider $k=0$.

Suppose $p$ is odd. If $\eps=-1$, the terms indexed by $j$ and
$p^h-j$ have opposite signs and congruent inverse squares modulo
$p^h$. If $\eps=1$, let $S$ denote the sum. Multiplication by $2$
permutes the units modulo $p^h$, so $S\equiv S/4\pmod{p^h}$.
Consequently $3S\equiv0\pmod{p^h}$. This gives the asserted
divisibility, losing one power only at $3$.

For $p=2$ the sign on the odd residues is constant. Inversion
permutes these residues, so their inverse squares sum modulo $2^h$
to the sum of their squares. With $m=2^{h-1}$ this last sum is
\begin{equation}\label{eq:oddsquares}
 \sum_{i=0}^{m-1}(2i+1)^2
 =4\frac{(m-1)m(2m-1)}6+4\frac{(m-1)m}2+m
 =\frac{m(4m^2-1)}3.
\end{equation}
Its valuation is $h-1$, since $4m^2-1$ and $3$ are odd.
\end{proof}

\subsection{A relative estimate for two binomial coefficients}
Fix $M,N>0$, $0\le B\le M+N$ and $d\ge1$ with $p^d\mid M,N,B$.
The possible upper left entries in the rectangle will be
\begin{equation}\label{eq:I}
 I=\{t\in\Z\colon \max(0,B-N)\le t\le\min(M,B),\ p\nmid t\}.
\end{equation}
Both endpoints of the underlying interval are multiples of $p^d$.
For each $1\le h\le d$, $I$ therefore splits into complete blocks
of the kind occurring in~\eqref{eq:arm}. We use only nonempty $I$.

\begin{lemma}[Gain over the minimum valuation]\label{lem:fiber}
Put
\[
 m_*=\min_{t\in I}\vp\left(\binom Mt\binom N{B-t}\right).
\]
For either choice of $\eps\in\{1,-1\}$,
\begin{equation}\label{eq:fiber}
 \vp\left(\sum_{t\in I}\eps^t\binom Mt\binom N{B-t}\right)
   \ge m_*+d-\eta_p .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1. Extract the common divisibility.}
Both $t$ and $B-t$ are units at $p$. They are positive, as $t=0$
and $t=B$ were excluded by $p\nmid t$. Hence
\begin{equation}\label{eq:unit}
 \binom Mt\binom N{B-t}
   =\frac{MN}{t(B-t)}U(t),\qquad
 U(t)=\binom{M-1}{t-1}\binom{N-1}{B-t-1}.
\end{equation}
Let $\mu=\min_{t\in I}\vp(U(t))$ and write $V(t)=p^{-\mu}U(t)$.
Each $V(t)$ is an integer and $m_*=\vp(MN)+\mu$.
Also
\[
 \frac1{t(B-t)}+\frac1{t^2}
       =\frac{B}{t^2(B-t)}\in p^d\Zp .
\]
After removing the factor $MNp^\mu$ it therefore suffices to show
\begin{equation}\label{eq:goal-V}
 \sum_{t\in I}\frac{\eps^t}{t^2} V(t)\in p^{d-\eta_p}\Zp .
\end{equation}

\emph{Step 2. Preserve precision after division by $p^\mu$.}
Fix $1\le h\le d$ and a block $kp^h<t<(k+1)p^h$ in $I$.
Writing $t=kp^h+b$ with $1\le b<p^h$ gives
\[
 q=\left\lfloor\frac{t-1}{p^h}\right\rfloor=k,\qquad
 q'=\left\lfloor\frac{B-t-1}{p^h}\right\rfloor=B/p^h-k-1 .
\]
Split $\binom{M-1}{t-1}=\prod_{1\le j<t}(M-j)/j$ at the
multiples of $p^h$. For $j=p^h\ell$ the factor is
$(M/p^h-\ell)/\ell$, whose product for $1\le\ell\le q$ is
$\binom{M/p^h-1}{q}$. Each of the remaining $t-1-q$ factors is
$-(1-M/j)$. This gives
\begin{equation}\label{eq:split}
 \binom{M-1}{t-1}
 =(-1)^{t-1-q}\binom{M/p^h-1}{q}
    \prod_{\substack{1\le j<t\\p^h\nmid j}}(1-M/j).
\end{equation}
In the last product $\vp(M/j)\ge d-h+1$.
Apply~\eqref{eq:split} also with $N,B-t,q'$ in place of $M,t,q$.
The sign in the product of the two formulas has exponent
$t-1-q+B-t-1-q'=B-2-q-q'$. Thus throughout this block
\begin{align*}
 U(t)&=c_{h,k}u_{h,t},\qquad u_{h,t}\in1+p^{d-h+1}\Zp,\\
 c_{h,k}&=(-1)^{B-2-q-q'}\binom{M/p^h-1}{q}
                             \binom{N/p^h-1}{q'} .
\end{align*}
The factor $c_{h,k}$ is constant on the block and
$\vp(c_{h,k})=\vp(U(t))\ge\mu$. In particular $p^{-\mu}c_{h,k}$
is integral at $p$. For any $t,t'$ in this block,
\begin{equation}\label{eq:local}
 V(t)-V(t')=p^{-\mu}c_{h,k}(u_{h,t}-u_{h,t'})
                      \in p^{d-h+1}\Zp .
\end{equation}
This is why the estimate in~\eqref{eq:fiber} retains the full
minimum valuation even when $\mu>0$.

\emph{Step 3. Sum the changes between successive block sizes.}
At each level $h$, choose one index from each block of length $p^h$
in $I$. Let $V_h$ equal the chosen value of $V$ on that whole
block. We have the exact identity
\[
 V=(V-V_1)+\sum_{h=1}^{d-1}(V_h-V_{h+1})+V_d.
\]
By~\eqref{eq:local}, $V-V_1$ is pointwise divisible by $p^d$.
For $h<d$ each block of length $p^h$ lies in a single block of
length $p^{h+1}$. The two chosen indices belong to this larger
block, so their values differ by a multiple of $p^{d-(h+1)+1}=p^{d-h}$.
Moreover $V_h-V_{h+1}$ is constant on the smaller block. Its
weighted sum with $\eps^t/t^2$ there belongs, by
Lemma~\ref{lem:arm}, to
\[
 p^{d-h}p^{h-\eta_p}\Zp=p^{d-\eta_p}\Zp .
\]
Finally $V_d$ is integral and constant on blocks of length $p^d$,
so the same conclusion follows directly at $h=d$. This proves
\eqref{eq:goal-V}. Restoring $MNp^\mu$ proves~\eqref{eq:fiber}.
\end{proof}

\begin{example}\label{ex:minimum}
Take $p=5$, $d=1$, $M=30$, $N=5$, $B=10$ and $\eps=1$.
The interval is $[5,10]$ and $I=\{6,7,8,9\}$. The four products in
the sum are
\[
 2\,968\,875,\quad20\,358\,000,\quad58\,529\,250,\quad71\,535\,750 .
\]
Their minimum valuation is three, whereas $\vp(MN)=\vp(150)=2$.
Here $\mu=1$. Their sum is $153\,391\,875=5^4\cdot245\,427$,
of valuation exactly four, as predicted by~\eqref{eq:fiber}.
\end{example}

\subsection{The primitive part of the table sum}
We can now recover the $d$ missing levels in~\eqref{eq:Wrect} when
$s=0$, up to the loss $\eta_p$.

\begin{proposition}\label{prop:unit}
For every $r\ge1$ the sum in~\eqref{eq:transport} over primitive
tables belongs to $p^{3r-\eta_p}\Z$. The same divisibility holds
for each group obtained by fixing a rectangle of precisely four
unit entries and all entries outside it.
\end{proposition}

\begin{proof}
In case~{\rm(i)} of Lemma~\ref{lem:min}, taking $s=0$ gives
$\vp(W_r(T))\ge3r$ term by term. For the other tables we fix the
rectangle $\RR$ and all exterior entries. Call each nonempty set
so obtained a \emph{fiber}. The rectangle is determined by the
unit entries, so no table is counted twice.

Permute rows and columns to put $\RR$ in the upper left corner.
The four corresponding entries of $A$ must be nonzero. Write
\[
 M=R_1-\sum_{j>2}t_{1j},\qquad
 N=R_2-\sum_{j>2}t_{2j},\qquad
 B=B_1-\sum_{i>2}t_{i1}.
\]
The remaining interior column sum is $M+N-B$ by equality of the
two totals. Each of $M,N,B$ is a multiple of $p^d$ by
\eqref{eq:d}, and $M,N>0$ since the interior entries are units.
Solving the four margin equations with $t=t_{11}$ gives
\begin{equation}\label{eq:rect}
 T|_{\RR}=\begin{pmatrix}t&M-t\\ B-t&N-B+t\end{pmatrix}.
\end{equation}
Nonnegativity gives $\max(0,B-N)\le t\le\min(M,B)$. The four
residues modulo $p$ are $t,-t,-t,t$, so the unit condition is
exactly $p\nmid t$. Every $t\in I$ is admissible because no
interior cell is a prescribed zero.

In this fiber the weight and sign take the form
\begin{align}
 W_r(T)&=K\binom Mt\binom N{B-t},
 & K&=\frac{\prod_i R_i!}{M!N!\prod_{(i,j)\notin\RR}t_{ij}!},
 \label{eq:K}\\
 \sigma_A(T)&=\sigma_0\eps^t,
 &\eps&=\alpha_{11}\alpha_{12}\alpha_{21}\alpha_{22}.
 \label{eq:eps}
\end{align}
For~\eqref{eq:K} first group the two interior parts of each active
row into a single part. The resulting row multinomials have product
$K\in\Z$. Splitting the two grouped parts gives the displayed
binomials. For~\eqref{eq:eps} the interior sign is
\[
 \alpha_{11}^{t}\alpha_{12}^{M-t}
 \alpha_{21}^{B-t}\alpha_{22}^{N-B+t}
 =\alpha_{12}^{M}\alpha_{21}^{B}\alpha_{22}^{N-B}
  (\alpha_{11}\alpha_{12}\alpha_{21}\alpha_{22})^t ,
\]
since a sign is its own inverse. All factors independent of $t$,
including the exterior signs, are absorbed into $\sigma_0$.

By~\eqref{eq:Wrect}, $\vp(K)+m_*=\min_{T\text{ in fiber}}\vp(W_r(T))
\ge3r-d$. Lemma~\ref{lem:fiber} now gives
\[
 \vp\left(\sum_{T\text{ in fiber}}\sigma_A(T)W_r(T)\right)
 \ge \vp(K)+m_*+d-\eta_p\ge3r-\eta_p .
\]
The assertion follows on adding the fibers.
\end{proof}

In Example~\ref{ex:carry}, take all entries of $A$ equal to one.
Then $(M,N,B)=(20,25,25)$ and $K=\binom{25}5^2$ has valuation two.
The product at $t=1$ is $20\cdot25=500$, of valuation three.
Every product is divisible by $5^3$ by~\eqref{eq:unit}. Thus
$m_*=3$ and the fiber sum has valuation at least $2+3+1=6$.

\section{Dividing a table by the prime}\label{sec:odd}

\subsection{A binomial quotient}
Let
\[
 \delta_p=\vp(12)=
 \begin{cases}
 0 & p\ge5,\\
 1 & p=3,\\
 2 & p=2.
 \end{cases}
\]
The next lemma is the positive-index form of Jacobsthal's
congruence used in \cite{Gessel,Straub}. We include a proof because
both the dependence on the three valuations and the sign at $2$
enter the table comparison.

\begin{lemma}[Jacobsthal's congruence]\label{lem:jac}
Let $H=K+L$ with $K,L>0$ divisible by $p$. Then
\begin{equation}\label{eq:jac}
 J_p(H,K)=\frac{\binom HK}{\binom{H/p}{K/p}}
 \equiv \xi_p(H,K)\pmod{p^{\vp(H)+\vp(K)+\vp(L)-\delta_p}},
\end{equation}
where $\xi_p(H,K)=1$ for odd $p$ and
$\xi_2(H,K)=(-1)^{(K/2)(L/2)}$. In particular $J_p(H,K)$ is a unit
in $\Zp$.
\end{lemma}

\begin{proof}
The quotient and the asserted sign are symmetric in $K,L$.
Interchange them if needed so that
\[
 k=\vp(K)\le l=\vp(L),\qquad a=\vp(H)\ge k\ge1 .
\]
Writing $\binom HK=\prod_{j=1}^K(1+L/j)$, the factors with $p\mid j$
form exactly $\binom{H/p}{K/p}$. All other factors are units and
\begin{equation}\label{eq:jac-product}
 J_p(H,K)=\prod_{\substack{1\le j<K\\p\nmid j}}(1+L/j).
\end{equation}
Pair $j$ with $K-j$. Each two-element orbit contributes
\begin{equation}\label{eq:jac-pair}
 (1+L/j)(1+L/(K-j))
 =1+\frac{KL+L^2}{j(K-j)}
 =1+\frac{HL}{j(K-j)}.
\end{equation}

Suppose first that all orbits have size two. This holds for odd
$p$ since an integral $K/2$ is then divisible by $p$. It also
holds at $2$ when $k\ge2$. Put
\[
 P_K=\sum_{\substack{1\le j<K/2\\p\nmid j}}\frac1{j(K-j)} .
\]
In the product of~\eqref{eq:jac-pair} the terms of degree at least
two in $HL$ are multiples of $p^{2(a+l)}$. Thus
\[
 J_p(H,K)-1\equiv HL P_K\pmod{p^{2(a+l)}} .
\]
For each unit $j$ one has
$1/(j(K-j))+1/j^2=K/(j^2(K-j))\in p^k\Zp$.
Summing over both members of each pair shows that
\[
 2P_K\equiv-\sum_{\substack{1\le j<K\\p\nmid j}}j^{-2}
     \pmod{p^k}.
\]
As $p^k\mid K$, the sum is a union of complete blocks of length
$p^k$. Lemma~\ref{lem:arm} gives
$\vp(P_K)\ge k-\eta_p-\vp(2)=k-\delta_p$.
The linear term therefore has valuation at least $a+l+k-\delta_p$,
and $2(a+l)\ge a+l+k$ controls the remainder. The sign is $1$
in all these cases.

It remains to treat $p=2$, $k=1$. The unpaired term at $j=K/2$ is
$C=1+2L/K$. All paired factors are congruent to $1$ modulo $2^{a+l}$.
If $l\ge2$, then $a=1$, $L/2$ is even and
\[
 v_2(C-1)=1+l-k=l=a+l+k-2 .
\]
If $l=1$, both $K/2,L/2$ are odd and $a\ge2$. Here
$C+1=2H/K$, so
\[
 v_2(C+1)=1+a-k=a=a+l+k-2 .
\]
The central term therefore has precisely the required sign and
precision in both cases. Multiplying by the other factors gives
\eqref{eq:jac}.
\end{proof}

\subsection{From binomials to row weights}
For a row with parts $m_1,\ldots,m_v$ of total $R$, put
$H_j=\sum_{i=j}^v m_i$. Cancelling successive factorials gives
\begin{equation}\label{eq:row}
 \prod_{j=1}^{v-1}\binom{H_j}{m_j}
 =\prod_{j=1}^{v-1}\frac{H_j!}{m_j!H_{j+1}!}
 =\frac{R!}{m_1!\cdots m_v!}.
\end{equation}
For $v=1$ both sides are $1$. A factor with $m_j=0$ or $m_j=H_j$
is $1$ at both scales and is omitted in applying
Lemma~\ref{lem:jac}. If all parts are divisible by $p^s$ for
$s\ge1$, division of~\eqref{eq:row} by its counterpart with every
part divided by $p$ gives a product of units $J_p(H_j,m_j)$.
All three integers $H_j,m_j,H_{j+1}$ are multiples of $p^s$, giving
precision at least $3s-\delta_p$ relative to the indicated sign.
We may order the parts differently in different rows. This freedom
will be useful when the minimum valuation occurs in only four
cells.

\begin{lemma}[Comparison of divisible tables]\label{lem:compare}
If $T\in\TT_r$, $r\ge1$, and $p$ divides every entry, then
\begin{equation}\label{eq:weight}
 W_r(T)-W_{r-1}(T/p)\equiv0\pmod{p^{3r-\delta_p}} .
\end{equation}
\end{lemma}

\begin{proof}
Set $W'=W_{r-1}(T/p)$ and $J=W_r(T)/W'$. By~\eqref{eq:row}, $J$
is a product of binomial quotients, hence a unit. We shall use
\begin{equation}\label{eq:two-valuations}
 \vp(W')=\vp(W_r(T)),\qquad
 \vp(W_r(T)-W')=\vp(W')+\vp(J-1).
\end{equation}
If $p=2$ and $r=1$ then $J\equiv1\pmod2$, which suffices since
$3r-\delta_2=1$. Below we assume $r\ge2$ whenever $p=2$.

\emph{All entries divisible by $p^r$.}
In this case $s=r$. Every nontrivial quotient has precision at
least $3r-\delta_p$ by~\eqref{eq:row}. All signs are positive,
since at $2$ the parts are divisible by four. Hence $J$ is
congruent to $1$ with that precision, and~\eqref{eq:two-valuations}
gives the claim.

\emph{At least three active rows or columns.}
Now $1\le s<r$. In case~{\rm(i)} of Lemma~\ref{lem:min} we have
$\vp(W')\ge3(r-s)$. Also $\vp(J-1)\ge3s-\delta_p$ by
\eqref{eq:row} when $p$ is odd or $s\ge2$. At $p=2$ and $s=1$
this bound means simply that $J$ is odd. Adding the estimates gives
$3(r-s)+3s-\delta_p=3r-\delta_p$.

\emph{Two active rows and two active columns.}
In case~{\rm(ii)} of Lemma~\ref{lem:min}, $s<d\le r$ with $d$ as
in~\eqref{eq:d}. In each active row choose the exterior parts first
in~\eqref{eq:row}, leaving the two interior parts to the end.
Initially $p^d\mid R_i$. Removing an exterior part, itself divisible
by $p^d$, leaves another multiple of $p^d$. Thus every choice of
an exterior part gives precision at least $3d-\delta_p$. The same
bound holds throughout each inactive row. Each of the two remaining
binomials has total divisible by $p^d$ and both parts of valuation
$s$, giving precision at least $d+2s-\delta_p$. This last value is
the smaller bound since $s<d$.

For $p=2$ we have $d\ge2$, so every exterior sign is positive.
If $s\ge2$ this holds for the last two binomials as well. If $s=1$,
both parts of each last binomial become odd upon division by two.
Each sign in~\eqref{eq:jac} is then $-1$ and their product is $1$.
Consequently $\vp(J-1)\ge d+2s-\delta_p$ for every $p$.
Now~\eqref{eq:Wrect} gives
\[
 \vp(W')+\vp(J-1)\ge(3r-d-2s)+(d+2s-\delta_p)=3r-\delta_p .
\]
This finishes the last case.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:general} for odd primes]
Write $C_r(A)=C_A(p^r\aaV,p^r\bbV)$.
The nonprimitive tables map bijectively to $\TT_{r-1}$ by division
by $p$. Since $\alpha^p=\alpha$ for $\alpha\in\{1,-1\}$ and $p$
odd, $\sigma_A(pT')=\sigma_A(T')$. It follows that
\begin{align}
 C_r(A)-C_{r-1}(A)
 &=\sum_{\substack{T\in\TT_r\\T\text{ primitive}}}\sigma_A(T)W_r(T)
 \notag\\
 &\quad+\sum_{T'\in\TT_{r-1}}\sigma_A(T')
      \bigl(W_r(pT')-W_{r-1}(T')\bigr).
 \label{eq:decomp}
\end{align}
The first sum has valuation at least $3r-\eta_p$ by
Proposition~\ref{prop:unit}. Each term in the second has valuation
at least $3r-\delta_p$ by Lemma~\ref{lem:compare}.
For odd $p$ the two losses agree and are $0$ for $p\ge5$ and $1$
for $p=3$. This proves~\eqref{eq:general}.
\end{proof}

\section{Signs at the prime two}\label{sec:two}
For a matrix with entries in $\{0,1\}$ all table signs are positive,
so~\eqref{eq:decomp} remains valid at $2$. Its two sums have
valuation at least $3r-1$ and $3r-2$, respectively. This proves
part~{\rm(i)} of Theorem~\ref{th:general} at $2$.

\subsection{Arbitrary signs}
Let $A_0=(|\alpha_{ij}|)$ and set
\[
 E_j=C_j(A)-C_j(A_0),\qquad
 C_j(A)=C_A(2^j\aaV,2^j\bbV),\quad j\ge0 .
\]
The two matrices have the same support. Subtracting their expansions
\eqref{eq:transport} leaves
\begin{equation}\label{eq:E-exact}
 E_j=-2\sum_{\substack{T\in\TT_j\\\sigma_A(T)=-1}} W_j(T).
\end{equation}
For $j\ge1$ every negative table has an odd entry, since even
exponents give only positive factors. Thus all tables in
\eqref{eq:E-exact} are primitive at $2$.

\begin{lemma}\label{lem:binary}
For arbitrary signs,
\begin{equation}\label{eq:E}
 v_2(E_0)\ge1,\qquad v_2(E_j)\ge3j\quad(j\ge1).
\end{equation}
If $A$ is symmetric with constant diagonal and $\aaV=\bbV$, the
second bound improves to $v_2(E_j)\ge3j+1$.
\end{lemma}
\begin{proof}
Evenness at $j=0$ follows from~\eqref{eq:E-exact}. For $j\ge1$
tables with at least three active rows or columns already have
$v_2(2W_j(T))\ge3j+1$ by Lemma~\ref{lem:min}. In a rectangular
fiber the four interior cells are odd and all others even. Therefore
the sign is constant throughout the fiber and is the product of the
four matrix entries in the rectangle. A negative fiber contributes
$-2$ times its unsigned weight. Applying Proposition~\ref{prop:unit}
to $A_0$ gives valuation at least $1+(3j-1)=3j$.

Suppose now that $A$ is symmetric with constant diagonal and equal
margins. Let $I_1,I_2$ be the two-element sets of active row and
column indices of a negative fiber. If $I_1=I_2=\{i,k\}$ the
product of the four entries is
$\alpha_{ii}\alpha_{kk}\alpha_{ik}\alpha_{ki}
=\alpha_{ii}^2\alpha_{ik}^2=1$, since all four entries must be
nonzero. Thus $I_1\ne I_2$. Transposition maps the fiber onto a
distinct one with active sets $I_2,I_1$. It preserves the support
by symmetry and the margins by their equality. It also preserves
the weight, since the numerator in~\eqref{eq:weight-def} is fixed
and the denominator just permutes its factors. The signs agree by
symmetry. These fibers therefore occur in pairs of equal contribution
to~\eqref{eq:E-exact}, gaining one more factor of two.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:general}]
For $r\ge1$,
\[
 C_r(A)-C_{r-1}(A)
 = C_r(A_0)-C_{r-1}(A_0)+E_r-E_{r-1}.
\]
At $r=1$ all three terms on the right are even. For $r\ge2$,
their respective valuation bounds are $3r-2,3r,3r-3$, giving
$\max(1,3r-3)$ in all cases. Under the symmetry hypothesis the
last two bounds increase to $3r+1,3r-2$, which proves
part~{\rm(ii)}. This completes the proof for all primes.
\end{proof}

\section{Sharpness of the uniform exponents}\label{sec:opt}

The examples below use the central binomial coefficient
$L(N)=\binom{2N}{N}$. We need the exact valuation of a difference,
so we retain the first nonconstant term in the product used in
Lemma~\ref{lem:jac}.

\subsection{A paired product}
Let $N=p^t$ with $t\ge1$ and $N>2$. Taking $H=2N$ and $K=L=N$ in
\eqref{eq:jac-product}--\eqref{eq:jac-pair} gives
\begin{equation}\label{eq:pair}
 \frac{L(N)}{L(N/p)}
 =\prod_{\substack{1\le j<N\\p\nmid j}}(1+N/j)
 =\prod_{\substack{1\le j<N/2\\p\nmid j}}
       \left(1+\frac{2N^2}{j(N-j)}\right).
\end{equation}
There is no unpaired unit, since $N/2$ is either nonintegral or
even. Define
\[
 H(N)=\sum_{\substack{1\le j<N/2\\p\nmid j}}\frac{1}{j(N-j)}.
\]
Each nonconstant term in a single factor has valuation
$2t+\vp(2)$, so products of two or more such terms give
\begin{equation}\label{eq:pair-linear}
 \frac{L(N)}{L(N/p)}-1
    \equiv 2N^2 H(N)\pmod{p^{4t+2\vp(2)}} .
\end{equation}
Legendre's formula gives
\begin{equation}\label{eq:L-valuation}
 \vp(L(p^k))=\sum_{h\ge1}
 \left(\left\lfloor\frac{2p^k}{p^h}\right\rfloor
       -2\left\lfloor\frac{p^k}{p^h}\right\rfloor\right)
 =\begin{cases}0&p\ \text{odd},\\1&p=2.\end{cases}
\end{equation}
Indeed the terms vanish for $h\le k$, and for $h>k$ only $h=k+1$
with $p=2$ can contribute.

\subsection{Inverse squares at three and five}
Write $S_t=\sum_{1\le j<p^t,\ p\nmid j}j^{-2}$.

\begin{lemma}\label{lem:inv}
For $p=3$ we have $v_3(S_t)=t-1$, and for $p=5$ we have
$v_5(S_t)=t$. For these primes $\vp(H(p^t))=\vp(S_t)$.
\end{lemma}
\begin{proof}
First expand the summand in $2H(N)$ over the complete set of
units below $N$. For every such $j$,
\[
 \frac1{j(N-j)}
 =-\frac1{j^2}(1-N/j)^{-1}
 \equiv -j^{-2}-Nj^{-3}\pmod{p^{2t}}.
\]
The terms $j^{-3}$ and $(N-j)^{-3}$ cancel modulo $p^t$.
As $N=p^t$, we obtain
\begin{equation}\label{eq:H-S}
 2H(N)\equiv-S_t\pmod{p^{2t}} .
\end{equation}

To lift $S_t$ from one level to the next, take $t\ge2$ and set
$Q=p^{t-1}$. Write $j=a+kQ$ uniquely with $1\le a<Q$,
$p\nmid a$ and $0\le k<p$. The binomial expansion modulo $p^{3t-3}$
gives
\[
 (a+kQ)^{-2}\equiv a^{-2}-2kQ a^{-3}+3k^2Q^2 a^{-4}
                       \pmod{p^{3t-3}}.
\]
Let $S^{(m)}_{t-1}=\sum_{1\le a<Q,\ p\nmid a}a^{-m}$. Summing,
\begin{align}
 S_t\equiv{}&pS_{t-1}
 -2Q\left(\sum_{k=0}^{p-1}k\right)S^{(3)}_{t-1}
 +3Q^2\left(\sum_{k=0}^{p-1}k^2\right)S^{(4)}_{t-1}
       \pmod{p^{3t-3}}.\label{eq:S-lift}
\end{align}
For $p=3$ the linear term contains $3Q$ and $Q^2$ is divisible
by $3^t$ since $2t-2\ge t$. Hence
$S_t\equiv3S_{t-1}\pmod{3^t}$. The initial value
$S_1=1+1/4=5/4$ has valuation zero. Inductively, if
$v_3(S_{t-1})=t-2$, the leading term has valuation $t-1<t$,
which determines $v_3(S_t)$.

For $p=5$ the sums of $k$ and $k^2$ in~\eqref{eq:S-lift} are
$10$ and $30$. Pairing $a$ with $Q-a$ gives
$S^{(3)}_{t-1}\equiv0\pmod{5^{t-1}}$. The linear and quadratic
terms both have valuation at least $2t-1\ge t+1$. The remainder
has valuation at least $3t-3\ge t+1$, including $t=2$. Thus
$S_t\equiv5S_{t-1}\pmod{5^{t+1}}$. Here
$S_1=1+1/4+1/9+1/16=205/144$ has valuation one. If
$v_5(S_{t-1})=t-1$, then $5S_{t-1}$ has valuation $t<t+1$,
as required. Finally both valuations are less than $2t$ and $2$
is a unit at these primes. Equation~\eqref{eq:H-S} gives the last
assertion.
\end{proof}

\subsection{The binary half-sum}
For $p=2$, $t\ge2$, and $N=2^t$, reduce the sum defining $H(N)$
directly modulo $2^{t-1}$. Its indices are all the units modulo
$2^{t-1}$. Since $N-j\equiv-j\pmod{2^{t-1}}$, inversion on this
unit group gives
\[
 H(N)\equiv-\sum_{\substack{1\le j<2^{t-1}\\2\nmid j}}j^{-2}
       \equiv-\sum_{i=0}^{2^{t-2}-1}(2i+1)^2\pmod{2^{t-1}}.
\]
By~\eqref{eq:oddsquares} with $m=2^{t-2}$ the last sum has
valuation $t-2<t-1$. Consequently $v_2(H(N))=t-2$.

\begin{proof}[Proof of Proposition~\ref{prop:optimal}]
For $p=3,5$, take the $2\times2$ all-ones matrix with both margins
$(1,1)$. At scale $N=p^r$ the coefficient is
$[x^Ny^N](x+y)^{2N}=L(N)$. By Lemma~\ref{lem:inv}, the term
$2N^2H(N)$ in~\eqref{eq:pair-linear} has valuation
$2r+(r-1)=3r-1$ at $3$ and $2r+r=3r$ at $5$. Both are strictly
less than $4r$, the precision in~\eqref{eq:pair-linear}.
Multiplication by the unit $L(N/p)$ from~\eqref{eq:L-valuation}
preserves that valuation. The choice $\nnV=(1,1,0)$ realizes the
same coefficient in~\eqref{eq:G} by~\eqref{eq:two-sections}.

At $2$ take $A=\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)$
and again use both margins $(1,1)$. At scale $m$ the coefficient is
\begin{equation}\label{eq:binary-witness}
 F_m=[x^my^m](x^2-y^2)^m=
 \begin{cases}
  0&2\nmid m,\\
  (-1)^{m/2}L(m/2)&2\mid m .
 \end{cases}
\end{equation}
Indeed a term contributing $y^m$ must select $m/2$ copies of
$-y^2$. The values $F_1=0$, $F_2=-2$, $F_4=6$ give successive
differences of valuations one and three. For $r\ge3$ both signs
in~\eqref{eq:binary-witness} at $m=2^r,2^{r-1}$ are positive.
Writing $t=r-1$ and $N=2^t$, the difference is $L(N)-L(N/2)$.
By the binary half-sum computation the linear term
in~\eqref{eq:pair-linear} has valuation
$1+2t+(t-2)=3t-1<4t+2$. The factor $L(N/2)$ has valuation one
by~\eqref{eq:L-valuation}. The difference therefore has valuation
$3t=3r-3$.
\end{proof}

\begin{example}[Small primes for the Askey--Gasper series]\label{ex:G}
The exponents in Theorem~\ref{th:G} also admit no increase by one
valid simultaneously at all heights. For instance,
\[
\begin{aligned}
 G(4,4,4)-G(2,2,2)&=346-10=336=2^4\cdot21,\\
 G(3,3,6)-G(1,1,2)&=400-4=396=3^2\cdot44,\\
 G(5,5,0)-G(1,1,0)&=252-2=250=5^3\cdot2 .
\end{aligned}
\]
The first and third lines follow from~\eqref{eq:two-sections}.
For the second line, formula~\eqref{eq:indep} below gives
$18\,480-30\,240+13\,440-1\,280=400$ and $12-8=4$.
\end{example}

\section{Arbitrary weights and a sharp test on rectangles}\label{sec:weights}

In this section $\mathcal O$ is the ring of integers of any finite
unramified extension of $\mathbb Q_p$, with $v_p(p)=1$. Let $A$
have arbitrary entries in $\mathcal O$ and write $A^{[p]}$ for the
matrix obtained by taking the $p$th power of each entry. Define
\[
 \Delta_r(A)= C_A(p^r\aaV,p^r\bbV)
       - C_{A^{[p]}}(p^{r-1}\aaV,p^{r-1}\bbV).
\]
The lower matrix occurs naturally because
$\prod_{ij}\alpha_{ij}^{p t_{ij}}=\prod_{ij}(\alpha_{ij}^p)^{t_{ij}}$.
For this comparison, divisibility up to $p^{3r-\delta_p}$ is
determined by the two-by-two submatrices alone.

\subsection{An obstruction from the two opposite products}
For $z\in\mathcal O$ with $1-z$ a unit define
\begin{equation}\label{eq:Lweight}
 L_p(z)=\lim_{h\to\infty}
    \frac{\displaystyle\sum_{\substack{1\le j<p^h\\p\nmid j}}
                     z^j/j^2}{1-z^{p^h}}.
\end{equation}
When $v_p(z)>0$ this is the convergent series
$\sum_{j\ge1,\,p\nmid j}z^j/j^2$. The normalization permits
unit arguments away from the residue class of one.

For any rectangle of $A$, let $x$ and $y$ be the two products of
opposite corners. Assign to this rectangle the number
\begin{equation}\label{eq:nuR}
 \nu(x,y)=
 \begin{cases}
  +\infty,&x\equiv y\pmod p,\\
  v_p(L_p(x/y)),&x\not\equiv y\pmod p,\quad y\in\mathcal O^\times .
 \end{cases}
\end{equation}
In the second case interchange $x,y$ when necessary to make $y$
a unit. We show below that the choice is immaterial.
Let $\nu(A)$ be the minimum over all rectangles, with empty
minimum $+\infty$.

\begin{theorem}[Weighted rectangle criterion]\label{th:weighted}
For all margins and $r\ge1$,
\begin{equation}\label{eq:weight-bound}
 v_p(\Delta_r(A))\ \ge\
 \min\{3r-\delta_p,\ 2r+\nu(A)\}.
\end{equation}
If $2r+\nu(A)<3r-\delta_p$, equality holds for the margins
equal to one on the two rows and two columns of any minimizing
rectangle and zero elsewhere. Thus for fixed $r$ the congruence
modulo $p^{3r-\delta_p}$ for all margins is equivalent to the
same congruence on these two-row, two-column tests. It holds at
all heights for all margins exactly when $\nu(A)=+\infty$.
\end{theorem}

\begin{lemma}\label{lem:weighted-block}
Put
\[
 B_h(x,y)=\sum_{\substack{1\le j<p^h\\p\nmid j}}
                \frac{x^j y^{p^h-j}}{j^2}.
\]
If $x\equiv y\bmod p$, then $v_p(B_h)\ge h-\eta_p$.
Otherwise the limit in \eqref{eq:Lweight} exists at $z=x/y$
with $y$ a unit, and
\[
 B_h(x,y)\equiv (y^{p^h}-x^{p^h})L_p(z)\pmod{p^h}.
\]
In particular $v_p(B_h)\ge\min(h,\nu(x,y))$, with equality
when $\nu(x,y)<h$.
\end{lemma}
\begin{proof}
If both entries are nonunits each summand has valuation at least
$p^h$. Otherwise choose $y$ a unit and write
$B_h=y^{p^h}D_h(z)$, with $D_h$ the numerator of~\eqref{eq:Lweight}.
Write $j=a+kp^h$ with $0\le k<p$ and $a$ ranging over the units
between $1$ and $p^h-1$. Reducing the reciprocal square modulo
$p^h$ gives
\[
 D_{h+1}(z)\equiv D_h(z)\sum_{k=0}^{p-1}z^{kp^h}\pmod{p^h}.
\]
When $1-z$ is a unit, $1-z^{p^h}$ is a unit since its reduction
is $(1-z)^{p^h}$. Division by $1-z^{p^{h+1}}$ gives agreement of the
successive normalized sums modulo $p^h$. Completeness proves both
existence and the claimed precision. Also $B_h(y,x)\equiv
B_h(x,y)\bmod p^h$ by $j\mapsto p^h-j$. This gives the same
valuation in~\eqref{eq:nuR} in either orientation, by letting
$h$ increase.

Now suppose $z\equiv1\bmod p$. Then $z^{p^h}\equiv1\bmod p^{h+1}$
by the binomial theorem. The expansion
\[
 (a+kp^h)^{-2}\equiv a^{-2}-2kp^h a^{-3}\pmod{p^{h+1}}
\]
shows that $D_{h+1}(z)\equiv pD_h(z)\bmod p^{h+1}$, since
$2\sum_{k=0}^{p-1}k=p(p-1)$. Lemma~\ref{lem:arm} at $h=1$
gives $v_p(D_1(z))\ge1-\eta_p$, proving the assertion by induction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:weighted}]
Replace the signs in~\eqref{eq:transport} by monomials in the weights.
The divisible tables still contribute multiples of $p^{3r-\delta_p}$
to the difference by Lemma~\ref{lem:compare}. Primitive tables with
at least three active rows or columns contribute multiples of $p^{3r}$.
In a remaining fiber use the notation of~\eqref{eq:rect}.
On a block $kp^h<t<(k+1)p^h$, set $j=t-kp^h$. Its entire weight
monomial has the form
\[
       \gamma_{h,k}\,x^j y^{p^h-j},\qquad
       x=\alpha_{11}\alpha_{22},\qquad y=\alpha_{12}\alpha_{21}.
\]
Indeed the exponents of $\alpha_{11},\alpha_{22}$ increase by $j$
from the lower endpoint, and the other two increase by $p^h-j$
from the upper endpoint. Both endpoints give nonnegative tables,
so the factor $\gamma_{h,k}$ is integral even for nonunit weights.

In Step~3 of Lemma~\ref{lem:fiber} the unweighted normalized
function $V$ is unchanged. Each constant block sum with the new
weight and denominator $t^2$ is congruent to
$\gamma_{h,k}B_h(x,y)$ modulo $p^h$. Lemma~\ref{lem:weighted-block}
gives valuation at least $\min(h-\eta_p,\nu(A))$. The difference
of consecutive approximations supplies $d-h$ additional powers,
giving at least $\min(d-\eta_p,\nu(A))$ throughout. The first
remainder and the replacement of $1/(t(B-t))$ by $-1/t^2$ both
have precision $d$. Restoring the common factors, the fiber has
valuation at least
\[
 3r-d+\min(d-\eta_p,\nu(A))
    \ \ge\ \min(3r-\delta_p,2r+\nu(A)).
\]

For the converse use the stated margins on one rectangle. Put
$N=p^r$. The primitive sum is exactly
$\sum_{p\nmid j,\,0<j<N}\binom Nj^2 x^j y^{N-j}$.
Suppose $\nu=\nu(A)<r-\delta_p$. In particular the chosen
rectangle has distinct products modulo $p$. We claim that
\begin{equation}\label{eq:weighted-leading}
 p^{-2r}\Delta_r(A)\equiv B_r(x,y)\pmod{p^{\nu+1}} .
\end{equation}
The divisible-table contributions vanish at this precision. For
the other terms write
$\binom Nj^2/N^2=j^{-2}\binom{N-1}{j-1}^2$.
On a block of length $p^h$ the last square is constant modulo
$p^{r-h+1}$ by~\eqref{eq:split}. On the full block of length
$p^r$ take the representative $j=1$, with value one. The same
telescoping as above shows that the discrepancy from this constant
is a sum of terms of valuation at least
\[
 r-h+\min(h,\nu)\ge\nu+1\qquad (1\le h<r),
\]
plus a remainder of valuation at least $r$. Here we used the
distinct-product case of Lemma~\ref{lem:weighted-block}.
Since $B_r(x,y)$ has valuation $\nu$, this proves sharpness.
\end{proof}

\subsection{Consequences and limitations}
For odd $p$, the choice $x=-y$ with $y$ a unit gives
$L_p(-1)=0$ by pairing $j$ with $p^h-j$. Thus every rectangle
with equal residues, opposite products or a zero product has
$\nu(x,y)=+\infty$. In particular a support graph with no
four-cycle allows arbitrary weights at the cubic precision
$3r-\delta_p$. For a cycle of length $2d$ with $d\ge3$, this
gives, for every $z\in\mathcal O$ and $n\ge0$,
\begin{equation}\label{eq:franel-polynomial}
 \sum_{k=0}^{p^rn}\binom{p^rn}{k}^{d} z^k
   \equiv \sum_{k=0}^{p^{r-1}n}\binom{p^{r-1}n}{k}^{d} z^{pk}
        \pmod{p^{3r-\delta_p}}.
\end{equation}
Use the cyclic product of forms in Section~\ref{sec:wiesner}
and weight just one of the second choices by $z$. In fact
\eqref{eq:franel-polynomial} holds coefficientwise, as the proof
in the absence of rectangles uses only divisibility of integer
weights term by term. The same observation permits arbitrary edge
indeterminates on any graph without a four-cycle.

The congruence can fall to $2r$ on the smallest possible rectangle.
At $p=5$, take $x=2,y=1$. Then
$D_1(2)\equiv 2+4/4+8/9+16/16\equiv1\bmod5$.
Thus the valuation is exactly $2r$ for all $r$ on the unit
margins. Taking $x=p^a$, $y=1$, $a\ge1$, gives
$v_p(L_p(p^a))=a$ by its first term, hence every intermediate
valuation $2r+a<3r-\delta_p$ occurs as well.

\begin{corollary}[Integral weights without a change of matrix]\label{cor:rigid}
Fix any odd prime $p$. An integer matrix $A$ satisfies
\[
 C_A(p^r\aaV,p^r\bbV)\equiv C_A(p^{r-1}\aaV,p^{r-1}\bbV)
           \pmod{p^{3r-\delta_p}}
\]
for all margins and all $r\ge1$ if and only if each nonzero entry
is either a sign or a multiple of $p^{3-\delta_p}$, and no
fully supported rectangle has one opposite product a unit and
the other a nonunit. In particular, the integer matrices satisfying
these congruences for every $p\ge5$ are exactly the sign and zero
matrices.
\end{corollary}
\begin{proof}
An isolated entry $a$ gives the difference $a^{p^r}-a^{p^{r-1}}$.
For $p\mid a$ the test at $r=1$ forces the stated divisibility.
For a unit with $a^{p-1}\ne1$ its valuation is
$v_p(a^{p-1}-1)+r-1$. Indeed raising a number in $1+p\Zp$
to the $p$th power increases the valuation of its difference from
one by exactly one, by binomial expansion at odd $p$.
This linear growth contradicts the required precision. The only
integer roots of $a^{p-1}=1$ are the signs.

For a fully supported rectangle with $x$ a nonzero nonunit
of valuation $a\ge3-\delta_p$ and $y$ a sign, take the unit
margins as in~\eqref{eq:weighted-leading}. At scale $p^j$ the term
at $k=0$ is $y$. Among the terms at $k\ge1$, the first has
valuation $2j+a$ and every other term has strictly larger valuation.
Indeed
\[
 v_p\left(\binom{p^j}{k}^2 x^k y^{p^j-k}\right)
 =2j-2v_p(k)+ak,
\]
since $\binom{p^j-1}{k-1}$ is a unit by the product formula.
For $k\ge2$, $a(k-1)>2v_p(k)$ as $a\ge2$ and $p\ge3$.
Thus the difference at consecutive scales has valuation
$2r-2+a$ and violates the cubic bound for large $r$.

Conversely, assume the stated conditions and replace every nonunit
entry by zero, obtaining a sign and zero matrix. Consider a table
at scale $p^j$ whose monomial uses a nonzero nonunit. Let $s$
be the least valuation of its positive exponents on nonunit
entries, capped at $j$. At each level $s<k\le j$ there are at
least two rows and two columns with nonzero residues.
If precisely two of each occur, the four intersections are the
only entries with nonzero residues and those residues alternate
between $t$ and $p^k-t$. One opposite pair contains a nonunit
by choice of $s$, so the other pair must also contain a nonunit.
In particular the sum of all exponents on nonunit entries is
at least $p^k$.

Choose $h$ to be the largest such two-by-two level, taking $h=s$
if there is none. The exponent sum is at least $p^h$ in either
case. Above $h$ Lemma~\ref{lem:carry} supplies at least three
powers per level. Thus the entire summand has valuation at least
\[
 3(j-h)+(3-\delta_p)p^h\ge 3(j+1)-\delta_p ,
\]
because $(3-\delta_p)(p^h-1)\ge3h$ for odd $p$.
This works for both $j=r-1$ and $j=r$. Theorem~\ref{th:general}
on the matrix with nonunits removed finishes the proof.
Finally each fixed nonzero integer is a unit at some prime $p\ge5$.
\end{proof}

\subsection{An unchanged matrix over a valued extension}\label{sec:untwisted}
Let $K$ be an extension field of $\mathbb Q_p$ with a
nonarchimedean valuation extending $v_p$ and taking finite
values in $\mathbb R$ on $K^\times$. Write $\mathcal O_K$
for its valuation ring. Neither algebraicity nor discreteness
is required. All coefficient comparisons involve finite sums
of products of elements of $K$. Embedding $K$ isometrically
in its completion preserves each comparison, so for the
convergent series below we may assume $K$ complete. Retain the notation
$C_j(A)=C_A(p^j\aaV,p^j\bbV)$ and put
\[
 h_p(r)=3r-\delta_p,\qquad
 h_2^-(r)=\max(1,3r-3),\qquad
 \mu_{p-1}=\{a\in\mathbb Z_p^\times:a^{p-1}=1\}.
\]
We call a rectangle full if its four entries are nonzero.
Its two opposite products are denoted by $x$ and $y$.
The following binary constant uses the full series, including
the even indices, in contrast with~\eqref{eq:Lweight}.

\begin{lemma}\label{lem:binary-zero}
There is a unique nonzero $\rho\in4\mathbb Z_2$ with
\[
 \operatorname{Li}_2(\rho)=0,\qquad
 \operatorname{Li}_2(z)=\sum_{k\ge1}\frac{z^k}{k^2}\quad(v_2(z)>0).
\]
It has valuation two. In every complete valued extension of
$\mathbb Q_2$ as above it is the only nonzero root with
$v_2(z)\ge3/2$.
\end{lemma}
\begin{proof}
For $a=v_2(z)>0$ finite, the $k$th term has valuation
$ka-2v_2(k)$, which tends to infinity. If $3/2\le a<2$ then
the second term has valuation $2a-2<a$. The third term has
valuation $3a$. For $k\ge4$ the difference from the second
valuation is at least
\[
 (k-2)\tfrac32-2\log_2 k+2>0,
\]
since the expression equals one at four and is increasing thereafter.
The second term therefore cannot cancel.

For $a\ge2$ write $z=4u$. Removing the zero at the origin gives
\[
 \frac{\operatorname{Li}_2(4u)}{4u}
   =1+u+R(u),\qquad
 R(u)=\sum_{k\ge3}\frac{4^{k-1}}{k^2}u^{k-1}.
\]
All coefficients of $R$ belong to $4\mathbb Z_2$ and tend to zero.
Indeed $2(k-1)-2v_2(k)\ge2$ for $k\ge3$.
Factoring $u^i-v^i$ shows that
$v_2(R(u)-R(v))\ge v_2(u-v)+2$ on $\mathcal O_K$.
Iteration of $u\mapsto-1-R(u)$ starting at $-1$ gives a Cauchy
sequence in $\mathbb Z_2$, whose limit $u_*$ is congruent to
$-1$ modulo four. Two distinct fixed points in $\mathcal O_K$
would contradict the same inequality. Thus $\rho=4u_*$ has
all the asserted properties.
\end{proof}

\begin{theorem}[Unchanged weights at every prime]\label{th:untwisted}
Let $A$ be a rectangular matrix over $\mathcal O_K$.
For all margins and all $r\ge1$, consider
\begin{equation}\label{eq:unchanged-field}
 v_p\big(C_r(A)-C_{r-1}(A)\big)\ge h(r).
\end{equation}
The following lists are necessary and sufficient, with conditions
on opposite products imposed only on full rectangles.
\begin{enumerate}
\item[\rm(i)] For odd $p$ and $h=h_p$, each unit belongs to
$\mu_{p-1}$ and each nonunit has valuation at least $3-\delta_p$.
Opposite products are either both units or both nonunits.
For two unit products one requires $\nu(x,y)=+\infty$
in~\eqref{eq:nuR}.
\item[\rm(ii)] For $p=2$ and $h=h_2^-$, each unit is a sign and
each nonunit has valuation at least $3/2$. If $x$ is a nonunit
and $y$ is a unit, after interchanging them if necessary, one
requires $x/y=\rho$.
\item[\rm(iii)] For $p=2$ and $h=h_2$, use the conditions in
\textup{(ii)} with the nonunit threshold raised to two.
In addition, if both products are units, they must be equal.
\end{enumerate}
In each case it suffices to test the margins with value one on
a single row and column, and those with value one on two rows and
two columns, all other entries being zero, at every height.
\end{theorem}

\begin{proof}
\emph{Step 1. Isolated entries.}
With only one row and column selected, the difference is
$a^{p^r}-a^{p^{r-1}}$. For a nonzero nonunit its valuation is
$p^{r-1}v_p(a)$. At odd primes the largest ratio
$h_p(r)/p^{r-1}$ is $3-\delta_p$ at $r=1$, as
$(3-\delta_p)(p^j-1)\ge3j$ for $j\ge0$. At two the largest
ratios for $h_2^-$ and $h_2$ are $3/2$ and $2$, respectively.
Indeed the respective lists start with $1,3/2,3/2$ and
$1,2,7/4$, and thereafter division by two at each step
dominates the linear increase of the numerator.

For an odd-prime unit the first height gives
$v_p(a^{p-1}-1)\ge3-\delta_p$. If finite, this valuation increases
by exactly one per $p$th power by the binomial expansion, which
contradicts~\eqref{eq:unchanged-field} for large $r$. The roots
of $X^{p-1}=1$ already lie in $\mathbb Z_p$, by the simple roots
modulo $p$ and Hensel's lemma. For a binary unit the first height
gives $v_2(a-1)\ge1$, hence $v_2(a^2-1)\ge2$. Each further
squaring adds precisely one to a finite valuation above one.
Thus $a^2=1$.

\smallskip\noindent
\emph{Step 2. Unit rectangles and odd primes.}
At odd primes the unit entries are fixed under $a\mapsto a^p$.
For a rectangle of units, Theorem~\ref{th:weighted} applies over
$\mathbb Z_p$ and forces $\nu(x,y)=+\infty$. When exactly one
opposite product is a unit, the isolated rectangle argument of
Corollary~\ref{cor:rigid} still gives valuation $2r-2+v_p(x)$,
where $x$ is the nonunit. In that argument $y^{p^j}=y$ and
$v_p(x)\ge2$ suffice. This excludes such rectangles. Conversely,
the carry estimate at the end of that proof applies unchanged
to the nonunit terms, since it uses only the lower bound for
their valuations. On replacing every nonunit by zero, the
remaining matrix is fixed under the $p$th power map and has
$\nu=+\infty$. Theorem~\ref{th:weighted} proves sufficiency.

At two, for two unequal unit products $x=-y$, the coefficients
at scales $2$ and $4$ with both selected margins one are
$x^2+4xy+y^2=-2$ and $x^4+16x^3y+36x^2y^2+16xy^3+y^4=6$.
Their difference has valuation three, short of $h_2(2)=4$.
For sufficiency on the unit part alone, use
Theorem~\ref{th:general} at the weaker precision.
At the stronger precision every full unit rectangle has positive
sign. In Lemma~\ref{lem:binary} there is then no negative
rectangular fiber, so every negative contribution to $E_j$ for
$j\ge1$ has valuation at least $3j+1$. This proves the stronger
bound on the unit part.

\smallskip\noindent
\emph{Step 3. Necessity on a mixed binary rectangle.}
Take $x$ a nonzero nonunit, $y$ a sign and $z=x/y$.
For the isolated rectangle test at scale $2^j$ with $j\ge1$,
the factor $y^{2^j}$ equals one. Thus
\[
 C_j=\sum_{k=0}^{2^j}\binom{2^j}{k}^{\!2}z^k,\qquad
 \frac{C_j-1}{2^{2j}}=
 \sum_{k=1}^{2^j}\frac{z^k}{k^2}\binom{2^j-1}{k-1}^{\!2}.
\]
For each fixed $k$ the squared factor tends to one by the product
formula. Its valuation is nonnegative, and the tails are uniformly
bounded in valuation below by the minimum of $kv_2(z)-2v_2(k)$
over the tail. The last display therefore tends to
$\operatorname{Li}_2(z)$. Subtracting consecutive scales gives
\[
 \lim_{j\to\infty}2^{-2j}(C_{j+1}-C_j)=3\operatorname{Li}_2(z).
\]
Either bound in~\eqref{eq:unchanged-field} forces this limit
to vanish. By Step~1 and Lemma~\ref{lem:binary-zero} we have
$z=\rho$.

\smallskip\noindent
\emph{Step 4. Separating binary tables with a nonunit.}
Let $(a,b)=(3/2,0)$ for \textup{(ii)} and $(a,b)=(2,1)$ for
\textup{(iii)}. At scale $2^j$ we prove that the total over
tables using a nonzero nonunit has valuation at least $3j+b$.
This suffices at both $j=r$ and $j=r-1$ when $r\ge2$.
For $r=1$ the needed evenness follows directly from $a\ge1$.
Use $s$ and, when applicable, $d$ of Lemma~\ref{lem:min}
with $r$ replaced by $j$. A positive exponent on a nonunit is
at least $2^s$. If $s=j$ or at least three rows or columns are
active, the valuation is at least
\[
 3(j-s)+a2^s\ge3j+b.
\]
Here $a2^m\ge3m+b$ for all $m\ge0$ by Step~1.

Otherwise the four entries of minimum valuation form a rectangle.
If the sum of the exponents on nonunits is at least $2^d$, the
valuation is at least
\[
 3j-d-2s+a2^d\ge3j+b
\]
since $s<d$. This covers any positive use of a nonunit outside
the rectangle. It also covers nonunits on both opposite pairs,
because the residues of the four exponents modulo $2^d$ alternate
between $t$ and $2^d-t$, with $0<t<2^d$. Thus only mixed
rectangles remain. By Step~3's condition their nonunit product
has valuation two. As $2a>2$, exactly one cell is a nonunit.
Permute the rows and columns to put it in the upper left corner.

\smallskip\noindent
\emph{Step 5. Cancellation across all binary valuations.}
Fix the exterior and use $M,N,B$ of~\eqref{eq:rect}. The exterior
determines $d$, independently of $s$. We need only the exponents
$1\le t=t_{11}<2^d$. The lower endpoint $\max(0,B-N)$ is
divisible by $2^d$, so it is zero. Hence $N\ge B$, and
$M,B\ge2^d$. Every $t$ in this range is admissible and has
$s=v_2(t)<d$ at all four intersections. Thus the entire range
forms one group, with no table counted twice.

Let $K_0$ denote the integer $K$ of~\eqref{eq:K}. Apart from a
common unit, the sum of the group is
\[
 K_0\sum_{t=1}^{2^d-1}\binom Mt\binom N{B-t}\rho^t.
\]
In fact the weight at $t=0$ is a unit and the ratio of successive
weight monomials is $x/y=\rho$. Write
\begin{align*}
 \binom Mt&=\frac{M(-1)^{t-1}}{t}
            \prod_{i<t,\ i\ge1}(1-M/i),\\
 \frac{\binom N{B-t}}{\binom NB}
 &=\frac{B(B-1)\cdots(B-t+1)}{(N-B+1)\cdots(N-B+t)}\\
 &=\frac{B(-1)^{t-1}}{t}
   \frac{\prod_{i=1}^{t-1}(1-B/i)}{\prod_{i=1}^t(1+(N-B)/i)}.
\end{align*}
The signs cancel. Denote the product of the two remaining
correction factors by $U_t$, so the group sum up to a unit is
\[
 K_0\binom NB MB\sum_{t=1}^{2^d-1}\frac{\rho^t}{t^2}U_t,
 \qquad v_2(U_t-1)\ge d-\lfloor\log_2t\rfloor.
\]
Indeed the correction factors involve only multiples of $2^d$
divided by integers between one and $t$. At $t=1$, $U_1$ is a
unit and $s=0$, so~\eqref{eq:Wrect} bounds the valuation of the
integer prefactor below by $3j-d$.

Put $m=\lfloor\log_2t\rfloor$. Since $2^{m+1}\ge3m+1$ for
every $m\ge0$,
\[
 2t-2v_2(t)\ge 2^{m+1}-2m\ge m+1 .
\]
For $t<2^d$ this gives
$v_2(\rho^t(U_t-1)/t^2)\ge d+1$.
For $t\ge2^d$ it gives $v_2(\rho^t/t^2)\ge d+1$.
Consequently the inner sum equals $\operatorname{Li}_2(\rho)=0$
modulo $2^{d+1}$. The group has valuation at least $3j+1$,
which proves both binary assertions. The necessity arguments
used only the indicated tests, proving the last assertion as well.
\end{proof}

\begin{example}\label{ex:rho}
The matrix
$\left(\begin{smallmatrix}\rho&1\\1&1\end{smallmatrix}\right)$
satisfies the stronger unchanged congruence at two for every margin.
Replacing $\rho$ by $4$ violates it, since
$\rho/4\equiv-1\pmod4$. For unramified fields both nonunit
thresholds reduce to divisibility by four. For ramified fields
the weaker threshold is attained by the one-entry matrix
$(2\sqrt2)$. We make no inference about rationality of $\rho$.
\end{example}

\section{Generalized Franel numbers at a prime power minus one}\label{sec:wiesner}

For $n\ge0$ and $d\ge1$ put
\[
 F_d(n)=\sum_{k=0}^n\binom nk^d.
\]
The cyclic product $\prod_{i=1}^d(x_i+x_{i+1})^n$, with
$x_{d+1}=x_1$ and $d\ge2$, has coefficient $F_d(n)$ at
$(x_1\cdots x_d)^n$. Indeed the number of choices of the second
term must agree in all rows. Theorem~\ref{th:general} thus applies
to each of these sequences. The indices $p^q-1$ call for a
different application of the same block decomposition as in
\eqref{eq:split}. At these indices all individual binomial
coefficients are units. We vary the exponent $d$ and retain
the valuation of its change.

\begin{theorem}[Differences in the exponent]\label{th:franel}
Suppose $q\ge1$ and $p$ is odd. For distinct positive even integers $d,e$,
\begin{align}
 v_p\big(F_d(p^q-1)-F_e(p^q-1)\big)&=q+v_p(d-e),\label{eq:odd-diff}\\
 v_p\big(F_d(p^q-1)\big)&=q+v_p(d-1).\label{eq:odd-value}
\end{align}
For distinct positive odd integers $d,e$ and $q\ge4$,
\begin{equation}\label{eq:even-diff}
 v_2\big(F_d(2^q-1)-F_e(2^q-1)\big)=3q-3+v_2(d-e).
\end{equation}
\end{theorem}

For context, Calkin~\cite[Lemma~12]{Calkin19} proved that the
binary digit sum of $n$ is a lower bound for $v_2(F_d(n))$ for
every positive exponent $d$. At $n=2^q-1$ this gives $q$.
The formula above instead measures the valuation of the
difference at a fixed index when the exponent varies.
Wiesner~\cite{Wiesner} proposed the odd-prime valuation $q+m$ for
$d=p^m+1$ and the binary valuation $3q+m-3$ for $d=2^m+1$,
$q\ge5$. A refutation of the conjunction of the two assertions
was recorded by Genbox~\cite{Genbox}. The public reduction
\texttt{mo-496222.R1} by Ciphore~\cite{Ciphore} separately lists
the odd-prime assertion as proved in its second clause.
We make no priority claim for either the refutation or the
special odd-prime formula. Here \eqref{eq:odd-value} gives the
latter directly, since $d=p^m+1$ is even and $v_p(d-1)=m$.
Theorem~\ref{th:franel} concerns all pairs of exponents of the
specified parity. The following consequence answers the question
about adjusting the starting height as a function of $m$.

\begin{corollary}\label{cor:Wiesner}
For $q\ge4$ and $m\ge1$ the equality
$v_2(F_{2^m+1}(2^q-1))=3q+m-3$ holds exactly when
\[
 m< 2^q-3q+2.
\]
Above this threshold the valuation is $2^q-1$. At equality it is
strictly larger than $2^q-1$. Its exact value $2^q+1$ will follow
from Theorem~\ref{th:franel-three}.
\end{corollary}
\begin{proof}
Use $e=1$ in~\eqref{eq:even-diff} and
$F_1(2^q-1)=2^{2^q-1}$. Two terms of distinct valuations have
sum of valuation equal to the smaller one. At equality both
normalized terms are odd, so their sum is even. For example,
$q=5$, $m=20$ gives valuation $31$ in place of $32$.
\end{proof}

For fixed $m\ge1$, the smallest permissible starting height in
Wiesner's range is therefore
\[
 q_0(m)=\min\{q\ge5:2^q-3q+2>m\}.
\]
Indeed $2^{q+1}-3(q+1)+2-(2^q-3q+2)=2^q-3>0$ in this
range, and the threshold tends to infinity. All smaller heights
in the original range fail by the corollary.

\subsection{Removing the multiples of the prime}
For $0\le k<p^q$ define
\[
 U_q(k)=(-1)^k\binom{p^q-1}{k}=\prod_{i=1}^k(1-p^q/i),
 \qquad U_0(0)=1 .
\]
Every factor is in $1+p\Zp$. Isolating $i$ divisible by $p$ gives
\begin{equation}\label{eq:franel-split}
 U_q(pl+b)=U_{q-1}(l)
     \prod_{\substack{1\le i\le pl+b\\p\nmid i}}(1-p^q/i)
 \quad(0\le b<p).
\end{equation}

For distinct positive integers $d,e$ write
$g(x)=(x^d-x^e)/(d-e)$. We first work at an odd prime.
For $x\in1+p\Zp$, $g(x)\equiv x-1\bmod p^2$.
More generally, if $Y\in p^q\Zp$, then
\begin{equation}\label{eq:odd-increment}
 g(x(1+Y))-g(x)\equiv Y\pmod{p^{q+1}} .
\end{equation}
Indeed take $d>e$ by symmetry and set $D=d-e$.
The coefficient $\binom Dj/D=\binom{D-1}{j-1}/j$
has valuation at least $-v_p(j)$. For $j\ge2$ and odd $p$,
$jq-v_p(j)\ge q+1$. Thus
$((1+Y)^D-1)/D\equiv Y\bmod p^{q+1}$.
The case $x=1$ gives the first assertion on replacing $Y$ by $x-1$.
In general the difference is
\[
 ((1+Y)^e-1)g(x)+x^d(1+Y)^e\frac{(1+Y)^D-1}{D},
\]
which proves~\eqref{eq:odd-increment}.

Let $T_q=\sum_{0\le k<p^q}g(U_q(k))$. Modulo $p^{q+1}$ the last
product in~\eqref{eq:franel-split} equals $1-p^q H_b$, where
$H_b=\sum_{i=1}^b 1/i$. Each complete set of nonzero residues
has reciprocal sum zero modulo $p$, and all terms of degree at
least two contain $p^{2q}$. Therefore
\[
 T_q\equiv pT_{q-1}-p^{2q-1}\sum_{b=0}^{p-1}H_b
                     \pmod{p^{q+1}}.
\]
The sum is $\sum_{j=1}^{p-1}(p-j)/j\equiv1\bmod p$.
As $T_0=0$, induction gives $T_q\equiv-p^q\bmod p^{q+1}$.
For $d,e$ even, multiplying by $d-e$ proves~\eqref{eq:odd-diff}.
For $d$ even and $e=1$, use
$\sum_k U_q(k)=(1-1)^{p^q-1}=0$ to obtain~\eqref{eq:odd-value}.

\subsection{Binary sums with an auxiliary weight}
In the rest of this section $p=2$ and $d>e$ are odd.
Write $w_l=2l+1$ and $E=x\,d/dx$. We use $g$ as above and $H=Eg$.
The functions $g,H,EH$ are odd functions of $x$ and are integral
and $1$-Lipschitz on the odd units. For $g$ this follows from
\[
 g(x)=x^e\frac{x^D-1}{D},\qquad
 v_2(z^D-1)\ge v_2(D)+v_2(z-1)\quad(z\text{ odd}).
\]
The latter inequality follows by repeated squaring and then
factoring the odd power. Apply it also with $z=x/y$ for two
odd units $x,y$. The remaining assertions follow from
$H=dg+x^e$ and $EH=dH+e x^e$.

\begin{lemma}\label{lem:binary-weight}
Let $P$ be an integral $1$-Lipschitz function on the odd units,
$s\ge1$ and $0\le l<2^s$. Suppose that a weight $W(l)\in\Z_2$
satisfies
\[
 v_2(W(l)-W(k))\ge v_2(l-k)+b,\qquad b\in\{0,1\}.
\]
Then $\sum_l P(U_s(l))W(l)$ is divisible by $2^{s-1+b}$.
If $s\ge2$, $P$ is odd as a function and $W(l)=w_l^j$ for an odd
integer $j$ of either sign, the sum is divisible by $2^{s+1}$.
\end{lemma}
\begin{proof}
On an aligned block of length $2^a$, the sum of $W$ has valuation
at least $a-1+b$. To see this, pair the two halves of the block.
Their sums agree modulo $2^{a-1+b}$, and induction applies to twice
the first sum, starting at length one. On the same block
$U_s(l)$ is constant modulo $2^{s-a+1}$, since the factors added
inside the block have $v_2(i)\le a-1$. Replace $P(U_s(l))$ by
its first value on each such block. The approximations at lengths
$2^a$ and $2^{a+1}$ differ by a constant in $2^{s-a}\Z_2$ on
each smaller block. Multiplication by the weight sum gives
valuation at least $s-1+b$ at every step, including the final
constant approximation. This proves the first assertion.

For the second assertion, reflection $l\mapsto2^s-1-l$ negates
$U_s(l)$ and sends $w_l$ to $2^{s+1}-w_l$. Thus the full sum
equals twice its first half modulo $2^{s+1}$. On that half use
the same approximation argument with $b=1$, retaining $s$ in
the bound for $U_s$. Each difference contributes a multiple of
$2^s$. The final constant is multiplied by the sum of $j$th powers
of all odd residues modulo $2^s$. Pairing a residue with its
negative gives zero modulo $2^s$, since $s\ge2$.
\end{proof}

For $P=g,H$ and an odd unit $x$ expand
\[
 P(x(1+Y))=P(x)+Y EP(x)+\sum_{k\ge2}B_k(P,x)Y^k .
\]
The identities for $H$ above and
\[
 B_k(g,x)=\binom dk g(x)
   +x^e\frac{\binom dk-\binom ek}{d-e}
\]
give $v_2(B_k(P,x))\ge-v_2(k!)$, since $k!\binom Xk$ is an
integer polynomial. Also $2B_2(g,x)\equiv1\bmod2$ because
$d+e-1$ is odd, and $2B_2(H,x)\equiv1\bmod2$ as well.
For $Y\in2^s\Z_2$ and $s\ge2$ the terms with $k\ge3$ are in
$2^{2s}\Z_2$, by $ks-v_2(k!)\ge k(s-1)+1$.

\subsection{One odd moment determines the first surviving digit}
For odd $j\in\Z$ set
\[
 S_s(j)=\sum_{l=0}^{2^s-1} H(U_s(l))w_l^j .
\]
We claim that $v_2(S_s(j))=2s-1$ for $s\ge3$ and every such $j$.
For $s=2$ Lemma~\ref{lem:binary-weight} gives the lower bound
three for all $j$, and
\[
 S_2(1)=2(H(3)-3),\quad
 H(3)-3=3^e-3+d\,3^e(3^D-1)/D .
\]
Here $3^e-3$ is divisible by eight. Since $D$ is even,
$v_2(3^D-1)=v_2(D)+2$ by factoring $9^{D/2}-1$ and successively
squaring powers congruent to one modulo eight. Thus $v_2(S_2(1))=3$.
We only need the lower bound for the other indices at this base
level.

For $s\ge3$ put $N=2^s$, $X_l=U_{s-1}(l)$, and let
\[
 A_l=\sum_{i=0}^{l-1}w_i^{-1},\qquad
 Q_l=\prod_{i=0}^{l-1}(1-N/w_i).
\]
The weight $A_l$ is $1$-Lipschitz. Indeed any $2^a$ consecutive
odd reciprocals sum to zero modulo $2^a$, by pairing opposite
units modulo $2^{a+1}$ when $a\ge1$. By \eqref{eq:franel-split},
\[
 U_s(2l)=X_l Q_l,\qquad U_s(2l+1)=X_l Q_l(1-N/w_l).
\]
The two multipliers are $1-NA_l$ and $1-N(A_l+1/w_l)$ modulo
$2^{2s}$. Put $P_j(w)=(2w-1)^j+(2w+1)^j$.
Expansion to second order in the two multipliers gives
\begin{align}
 S_s(j)\equiv{}&\sum_l H(X_l)P_j(w_l)\notag\\
 &-N\sum_l EH(X_l)
       \left(A_lP_j(w_l)+\frac{(2w_l+1)^j}{w_l}\right)
       \pmod{2^{2s}} .\label{eq:binary-step}
\end{align}
In fact, the quadratic term divided by $2^{2s-1}$ has parity
$A_l^2+(A_l+1/w_l)^2\equiv1$ for each $l$. These contributions
sum to zero modulo two because $2^{s-1}$ is even. All higher
terms vanish at the indicated precision.

The second sum of~\eqref{eq:binary-step} is divisible by $2^s$
before multiplication by $N$. For the first weight use
\[
 P_j(w)=4\sum_{\substack{i\ge1\\ i\ {\rm odd}}}
                \binom ji 2^{i-1} w^i .
\]
The series converges at every odd $w$, also for negative $j$.
Thus $A_lP_j(w_l)/4$ is $1$-Lipschitz and
Lemma~\ref{lem:binary-weight} at level $s-1$ gives the bound
$2+(s-2)=s$. For the second weight write
$(2w_l+1)^j/w_l=w_l^{-1}+2V(w_l)$ with $V$ an integral
convergent power series. The reciprocal term uses the last
assertion of the lemma. The weight $V(w_l)$ satisfies the first
assertion with $b=1$.

Consequently
\[
 S_s(j)\equiv4jS_{s-1}(1)\pmod{2^{2s}}.
\]
Indeed each $i\ge3$ in the expansion of $P_j$ has the extra
factor $2^{i-1}$, and the preceding level gives
$v_2(S_{s-1}(i))\ge2s-3$. This proves by induction the exact
valuation $2s-1$ for every odd $j$ at $s\ge3$.

\begin{proof}[Proof of \eqref{eq:even-diff}]
Set $s=q$, $N=2^q$ and retain $X_l,Q_l,A_l$ as above.
Oddness of $d,e$ gives
\[
 \frac{F_d(N-1)-F_e(N-1)}{d-e}
   =\sum_l\left(g(X_l Q_l)-g(X_l Q_l(1-N/w_l))\right).
\]
Using the expansion of $g$ at $X_l Q_l$ gives the linear term
$N H(X_l Q_l)/w_l$. The quadratic contribution is
$-N^2 B_2(g,X_lQ_l)/w_l^2$. The higher terms vanish modulo
$2^{3q-2}$, since $k(q-1)+1\ge3q-2$ for $k\ge3$.
The function $2B_2(g,x)=d(d-1)g(x)+(d+e-1)x^e$ is integral
and $1$-Lipschitz. Replacing $X_lQ_l$ by $X_l$ in this function
costs a multiple of $2^q$. Lemma~\ref{lem:binary-weight} with
$b=1$ applied to $w_l^{-2}$ then gives valuation at least
$2q-1+(q-1)=3q-2$ for the entire quadratic sum.

Finally,
\[
 H(X_lQ_l)\equiv H(X_l)-N A_l EH(X_l)\pmod{2^{2q-1}}.
\]
The sum with weight $A_l/w_l$ gains $q-2$ by the lemma with
$b=0$. Hence the displayed difference quotient is congruent to
$N S_{q-1}(-1)$ modulo $2^{3q-2}$. Its valuation is exactly
$q+2(q-1)-1=3q-3$, as desired.
\end{proof}

\begin{remark}[The exceptional exponent]\label{rem:isometry}
For $q\ge4$ the function
$u\mapsto 2^{-(3q-2)}F_{1+2u}(2^q-1)$ on $\N$ is integral by
\eqref{eq:even-diff} and $2^q-1\ge3q-2$. It preserves all binary
distances. It therefore induces an injection, hence a permutation,
on the residues modulo $2^k$ for every $k$. The unique preimages of
zero are compatible and define $\beta_q\in\Z_2$. Thus for every
$u\in\N$ one has the exact formula
\[
 v_2(F_{1+2u}(2^q-1))=3q-2+v_2(u-\beta_q).
\]
In particular $v_2(\beta_q)=2^q-3q+1$ by taking $u=0$. Each extra
binary digit at the threshold in Corollary~\ref{cor:Wiesner}
can be computed by testing the two lifts of the preceding residue.
\end{remark}

\subsection{Three leading digits and the value at the binary threshold}

The first digit alone does not distinguish cancellation of one
additional power of two from deeper cancellation at the threshold.
Two further digits settle this issue.

\begin{theorem}\label{th:franel-three}
Let $d,e$ be distinct positive odd integers and $q\ge4$. Then
\[
 \frac{F_d(2^q-1)-F_e(2^q-1)}{2^{3q-3}(d-e)}
             \equiv 5-d-e\pmod8 .
\]
In particular, for $m=2^q-3q+2$,
\[
 \boxed{v_2(F_{2^m+1}(2^q-1))=2^q+1.}
\]
\end{theorem}

\begin{proof}
We keep the notation $g,H,E,U_s,w_l,A_l,Q_l$ above and suppose
$d>e$. For brevity put
\[
 \mathcal M_s(P,W)=\sum_{l=0}^{2^s-1}P(U_s(l))W(l).
\]
The expressions $g,H,EH,E^2H$ are integral, odd and $1$-Lipschitz
on the odd units. This follows successively from
$H=dg+x^e$ and $E(x^e)=ex^e$. The Taylor coefficients
$B_k(P,x)$ for $P=g,H,EH$ have the bounds already proved, since
$EH=dH+e x^e$. In particular $2B_2(P,x)$ is also integral, odd and
$1$-Lipschitz. The function $2B_3(g,x)$ is integral and
$1$-Lipschitz by the same polynomial formula, since $3!/2=3$
is odd.

\smallskip\noindent\emph{Step 1. Two stronger weight estimates.}
For $P=H,EH$ and $s\ge3$ we will use
\begin{align}
 v_2\mathcal M_s(P,w^j)&\ge 2s-1 &&(j\text{ odd}),\label{eq:weighted-first}\\
 v_2\mathcal M_s(P,A w^j)&\ge s+1 &&(j\in\Z).\label{eq:weighted-second}
\end{align}
Here $w^j$ denotes the weight $l\mapsto w_l^j$ and $A w^j$
means $l\mapsto A_l w_l^j$. For $H$ the first estimate is the
odd moment calculation above. For $EH$ repeat
\eqref{eq:binary-step} with $EH,E^2H$ in place of $H,EH$.
The parity of $2B_2(EH,x)$ is independent of the odd unit $x$,
so the quadratic terms still sum to zero at that precision.
All weight bounds remain valid. At $s=2$ the lower bound three
follows from Lemma~\ref{lem:binary-weight}. The same recurrence,
now using only divisibility, gives \eqref{eq:weighted-first}.

For \eqref{eq:weighted-second}, pair $l=2i,2i+1$ and replace
$P(U_s(l))$ by $P(X_i)$ with $X_i=U_{s-1}(i)$. Modulo $2^{s+1}$
the two errors before multiplication by the weights are
$-2^sEP(X_i)A_i$ and $-2^sEP(X_i)A_{i+1}$. The first is multiplied
by an even weight and the second by an odd one. The parity of
$EP(X_i)$ is constant, and $A_{i+1}\equiv i+1\bmod 2$. The total
error is therefore zero modulo $2^{s+1}$ since $2^{s-2}$ is even.

Write
\[
 A_{2i}=4G_i,\qquad
 G_i=\sum_{b<i,\ b\ge0}\frac{2b+1}{(4b+1)(4b+3)} .
\]
The summand changes by a multiple of $2^{a+1}$ when its argument
changes by $2^a$. The block-sum argument of
Lemma~\ref{lem:binary-weight} with $b=1$ therefore gives divisibility
of a sum of $2^a$ consecutive terms by $2^a$ (the argument also
applies to any translate). Hence $G_i$ is $1$-Lipschitz.
The paired weight is
\[
 4G_i\big((4i+1)^j+(4i+3)^j\big)+\frac{(4i+3)^j}{4i+1}.
\]
In the first term, the expression in parentheses is even and
its half is $1$-Lipschitz. The factor eight and the bound
$(s-1)-1$ at the smaller scale give at least $s+1$ powers of two.
For the remaining term write $w=2i+1$ and expand
\[
 \frac{(2w+1)^j}{2w-1}
 =-1-2(j+1)w+4V(w)
\]
with $V$ an integral restricted power series, also when $j<0$.
The constant cancels by the oddness of $P$ and reflection.
The term in $w$ gains at least $1+s$ by the second part of
Lemma~\ref{lem:binary-weight}. The last term gains $2+(s-1)$
by the first part with $b=1$. This proves \eqref{eq:weighted-second}.

\smallskip\noindent\emph{Step 2. A recurrence modulo $2^{2s+2}$.}
Let $s\ge6$, $N=2^s$, $X_l=U_{s-1}(l)$ and $j=1$ or $-1$.
The term linear in $N$ in \eqref{eq:binary-step} now vanishes
modulo $2^{2s+2}$. Indeed, each term in $A_lP_j(w_l)$ has a
factor four and a weight $A_lw_l^i$. The second estimate of
Step 1 gives a total of at least $2+s$ powers before multiplication
by $N$. Also
\[
 (2w+1)^j/w=w^{-1}+2j+4\binom j2w+8V_1(w)
\]
for an integral restricted series $V_1$. The reciprocal term gains
$2s-3\ge s+2$ by \eqref{eq:weighted-first} at $s-1$, the constant
cancels by reflection, and the two remaining terms gain at least
$2+s$ and $3+(s-1)$ by Lemma~\ref{lem:binary-weight}.

To control the quadratic terms put
\[
 C_l=\sum_{0\le i<i'<l}(w_iw_{i'})^{-1}.
\]
Then $Q_l\equiv1-NA_l+N^2 C_l\bmod 2^{3s}$.
The two multipliers at indices $2l,2l+1$ are $Q_l,Q_{l+1}$.
For $b=0,1$ the terms quadratic in $N$ are
\[
 \frac{N^2}{2}(2w_l-1+2b)^j
 \left(2EH(X_l)C_{l+b}
             +2B_2(H,X_l)A_{l+b}^2\right).
\]
Modulo eight, $A_i$ has period four since four successive odd
reciprocals sum to zero modulo eight. The identity
$2C_i=A_i^2-\sum_{k<i,\,k\ge0}w_k^{-2}$ shows that $2C_i$ has
period eight modulo eight. Thus every weight outside the functions
of $X_l$ in parentheses depends only on $l\bmod8$ at this precision.

On each aligned block of $2^{s-3}$ consecutive indices, $X_l$
is constant modulo eight by the product formula for $U_{s-1}$.
The four blocks have length divisible by eight. In blocks related
by reflection, the constants $X_l$ are negatives of each other
modulo eight. Each residue of $l$ modulo eight occurs equally often
in both blocks. Since $EH$ and $2B_2(H,\cdot)$ are odd and
$1$-Lipschitz, the sum after removing $N^2/2$ vanishes modulo eight.
This gives exactly the required precision $2^{2s+2}$.
All remaining errors have valuation at least $3s-2\ge2s+2$ by the
Taylor coefficient bounds.

Consequently only $P_j$ from the constant term is needed.
For $j=1$ it is $4w$, and for $j=-1$ it is
$-4w-16w^3-64w^5-\cdots$. By \eqref{eq:weighted-first} all
terms from degree five onwards vanish. We conclude that
\begin{align}
 S_s(1)&\equiv4S_{s-1}(1)\pmod{2^{2s+2}},\label{eq:plus-three}\\
 S_s(-1)&\equiv-4S_{s-1}(1)-16S_{s-1}(3)
                                  \pmod{2^{2s+2}}.\label{eq:minus-three}
\end{align}

\smallskip\noindent\emph{Step 3. Recovering the difference.}
Write $N=2^q$ and $X_l=U_{q-1}(l)$. We strengthen the final
calculation in the proof of \eqref{eq:even-diff} to
\begin{equation}\label{eq:franel-three-lift}
 \frac{F_d(N-1)-F_e(N-1)}{d-e}
      \equiv N S_{q-1}(-1)\pmod{2^{3q}}\qquad(q\ge4).
\end{equation}
First expand $g$ at $Y_l=X_lQ_l$ with multiplier $1-N/w_l$.
The terms of degree at least four have valuation at least
$4(q-1)+1\ge3q$. After extracting $N^3/2$ from the cubic term,
the remaining summands have constant parity since
$2B_3(g,\cdot)$ is integral and $1$-Lipschitz on odd units.
There are $2^{q-1}$ terms, giving the extra power required.

For the quadratic term set $P=2B_2(g,\cdot)$. We need
$\sum_l P(Y_l)w_l^{-2}\equiv0\bmod 2^{q+1}$.
First replace $Y_l$ by $X_l$. Since
$P(x)=d(d-1)g(x)+(d+e-1)x^e$, its linear error is
$-NA_l EP(X_l)$ modulo $2^{q+1}$. It vanishes in the sum by
constant parity of $EP(X_l)$ and the even number $2^{q-2}$ of
odd values of $A_l$. Now reflection negates $P(X_l)$ and replaces
$w_l^{-2}$ by $(N-w_l)^{-2}\equiv w_l^{-2}\bmod 2^{q+1}$.
This proves the required bound.

Finally consider the linear term $N\sum_l H(Y_l)/w_l$.
The correction $-N^2\sum_l EH(X_l)A_l/w_l$ is zero modulo
$2^{3q}$ by \eqref{eq:weighted-second} at height $q-1$.
The $N^3$ term involving $EH(X_l)C_l$ is already integral after
removing $N^3$, and the term involving $B_2(H,X_l)A_l^2$ again
gains the one missing power by parity. Terms of higher order vanish
by the Taylor bounds. This proves \eqref{eq:franel-three-lift}.

\smallskip\noindent\emph{Step 4. Finite initial identities uniform in the exponents.}
Write $d=1+2a$, $e=1+2b$ and $(a)_{\underline{k}}=a(a-1)\cdots(a-k+1)$.
For odd $x$ set $z=x^2-1\in8\Z_2$. Then
\[
 g(x)=x\sum_{k\ge1}\frac{z^k}{2k!}
 \frac{(a)_{\underline{k}}-(b)_{\underline{k}}}{a-b}.
\]
The last fraction is an integer, even when $a-b$ is highly
divisible by two, by polynomial division over $\Z$. The valuation
of $z^k/(2k!)$ is at least $3k-1-(k-1)=2k$. To compute modulo
$2^M$ only $1\le k\le\lfloor(M-1)/2\rfloor$ can contribute.

For $n=2^q-1$, $x_l=\binom nl$ and weights $\omega_l$, set
\[
 V_k=\frac1{2k!}\sum_{l=0}^n\omega_l x_l(x_l^2-1)^k.
\]
The following table gives all needed residues modulo $2^M$.
Here $\omega_l=1$ on the first three rows and
$\omega_l=(-1)^l(2l+1)$ on the last.
\[
\begin{array}{cccrrr}
 q&M&\text{largest }k&V_1&V_2& V_k\ (k\ge3)\\\hline
 4&12&5&512&3072&0\\
 5&15&7&4096&24576&0\\
 6&18&8&32768&196608&0\\
 5&12&5&512&0&0
\end{array}
\]
For reproducibility, start with $x_0=1$, use
$x_{l+1}=x_l(n-l)/(l+1)$ and form the numerator in integers.
Remove the power of two in $2k!$ before inverting its odd part
modulo $2^M$. The program \texttt{franel\_boundary.py} in
\texttt{new\_checks} performs these finite sums.

In the first three rows the difference quotient is $V_1+(a+b-1)V_2$,
which after division by $2^{3q-3}$ is
$1-2(a+b-1)=5-d-e$ modulo eight.
For the final row we need $H(x)=dg(x)+x(1+z)^b$.
The constant term of the second summand gives
$\sum_l(-1)^l(2l+1)\binom{31}l=0$ by evaluating $(1-X)^{31}$
and its derivative at $X=1$. Its next term contributes $2bV_1$.
Since $H$ is odd, this yields
\[
 S_5(1)\equiv 2^9(d+2b)=2^9(d+e-1)\pmod{2^{12}} .
\]

\smallskip\noindent\emph{Step 5. Propagation and the threshold.}
By \eqref{eq:plus-three},
$2^{1-2s}S_s(1)\equiv d+e-1\bmod8$ for every $s\ge5$.
In \eqref{eq:minus-three} the already established exact valuation
of $S_{s-1}(3)$ gives $2^{3-2s}S_{s-1}(3)\equiv1\bmod2$.
Hence for $s\ge6$
\[
 2^{1-2s}S_s(-1)\equiv-(d+e-1)-4\equiv5-d-e\pmod8 .
\]
Taking $s=q-1$ in \eqref{eq:franel-three-lift} proves the formula
for $q\ge7$. The three smaller heights are covered by the table.

At $m=2^q-3q+2$ we have $m\ge6$. Put $d=1+2^m$ and $e=1$.
Then $5-d-e\equiv3\bmod8$ and $3q-3+m=2^q-1$.
Since $F_1(2^q-1)=2^{2^q-1}$, it follows that
\[
 2^{-(2^q-1)} F_{1+2^m}(2^q-1)\equiv1+3=4\pmod8.
\]
This is precisely the second assertion.
\end{proof}

\section{From diagonal congruences to the full coefficient array}\label{sec:az}

For Straub's Example~3.9~\cite{Straub} put
\[
 S=x_1+x_2+x_3+x_4,\qquad M=x_1x_2x_3x_4,\qquad
 Z(\nnV)=[\xx^{\nnV}]\frac1{1-S+27M}.
\]
We use the rectangular theorem on the diagonal and recover all
other directions by an argument with the Cartier operator.

\begin{theorem}[Straub's Conjecture 3.10]\label{th:az}
For every prime $p\ge5$, every $r\ge1$ and every $\nnV\in\N^4$,
\begin{equation}\label{eq:az-all}
 Z(p^r\nnV)\equiv Z(p^{r-1}\nnV)\pmod{p^{3r}} .
\end{equation}
\end{theorem}

The statement of Theorem~\ref{th:az} also appears in
\cite[Theorem~1]{Eriksson}. Its two diagonal tests and singular
point relation overlap the argument below. We include the proof
to show how the rectangular theorem supplies the scalar input
and how the general weight restriction in
Proposition~\ref{prop:az-bounded} reduces the number of tests.
The diagonal supercongruence is due to Alinquant and
Osburn~\cite[Theorem~1.2]{AO}. We explain below how to recover this
input from Gorodetsky's constant term and the rectangular theorem.
Only the base indices $m(1,1,1,1)$ for $m=1,2,3$ at each successive
pair of scales are needed. We first give a reduction in arbitrary
dimension.

\subsection{Controlling the numerator after Cartier extraction}

Eriksson~\cite[Theorem~2]{Eriksson} also gives a bounded test
for multiaffine denominators. The box of indices with every
coordinate below $k$ is the case $w(\mathbf u)=\max_i u_i$
of the test proved here. The use of a different weight below
exploits the support of the particular denominator. In either
form the tests are required at each height up to the chosen
one.
Let $D\in\Zp[x_1,\ldots,x_d]$ have constant term one. For an exponent
$\mathbf u\in\N^d$ choose a nonnegative weight $w(\mathbf u)$ that is
subadditive, homogeneous under multiplication by positive integers,
has finite sublevel sets and satisfies $w(\mathbf u)\le1$ on the
support of $D$. Thus $w(\mathbf 0)=0$. Write $V_m$ for the
$\Zp$-module of polynomials supported on $w(\mathbf u)<m$. Define
\[
 \mathcal C\left(\sum_{\mathbf u}a_{\mathbf u}\xx^{\mathbf u}\right)
  =\sum_{\mathbf u}a_{p\mathbf u}\xx^{\mathbf u},
 \quad
 \mathcal H_a=\left\{\sum_{i\ge0}p^i\frac{P_i}{D^{a+i}}:
                         P_i\in V_{a+i}\right\}\quad(a\ge1).
\]
All congruences of series are coefficientwise. These sums converge
$p$-adically since $D$ is invertible at the origin. The strict
inequality defining $V_m$ will be important for counting monomials.

\begin{lemma}\label{lem:az-classes}
For $1\le a\le p$ one has $\mathcal C\mathcal H_a\subseteq\mathcal H_1$.
For all $a\ge1$, if $H\in\mathcal H_a$ is divisible coefficientwise by
$p$, then $H/p\in\mathcal H_{a+1}$.
\end{lemma}
\begin{proof}
Put $E=(D(\xx^p)-D(\xx)^p)/p$, with coordinatewise powers on vectors.
The polynomial $E$ is integral by reduction modulo $p$ and has
weights at most $p$. For the summand of index $i$ take
$m=a+i$ and $\ell=\lceil m/p\rceil$. Using
$\mathcal C(A(\xx)J(\xx^p))=(\mathcal CA)(\xx)J(\xx)$, the negative
binomial expansion gives
\begin{align}
 \mathcal C\left(\frac{p^iP_i}{D^m}\right)
 &=p^i\mathcal C\left(
       \frac{P_i D^{p\ell-m}}{(D(\xx^p)-pE)^\ell}\right)\notag\\
 &=\sum_{j\ge0}p^{i+j}\binom{\ell+j-1}j
   \frac{\mathcal C(P_iD^{p\ell-m}E^j)}{D^{\ell+j}} .
 \label{eq:az-exp}
\end{align}
Before extraction the numerator has weights strictly less than
$m+p\ell-m+pj=p(\ell+j)$. After extraction it belongs to
$V_{\ell+j}$. Since $a\le p$, one has $\ell\le1+i$. Multiplying the
numerator and denominator by $D^{1+i-\ell}$ puts the term in the
required form at index $i+j$ of $\mathcal H_1$. Only finitely many
pairs contribute to each index.

For the second assertion, reduction modulo $p$ gives $P_0/D^a=0$,
so every coefficient of $P_0$ is divisible by $p$. On dividing by
$p$, the initial numerator over $D^{a+1}$ is
$D(P_0/p)+P_1\in V_{a+1}$. The remaining numerators shift by one
index.
\end{proof}

\begin{proposition}[A bounded set of coefficient tests]\label{prop:az-bounded}
Let $1\le k<p$, $F=1/D$ and
$T_j=\mathcal C^j F-\mathcal C^{j-1}F$ for $j\ge1$. Suppose that
$T_j\in p^{kj}\Zp[[\xx]]$ holds for $1\le j<r$. Then
\begin{equation}\label{eq:az-residual}
 G_r=p^{-k(r-1)}T_r\in\mathcal H_1,\qquad
 D^kG_r\equiv P\pmod{p^k},\quad P\in V_k .
\end{equation}
In particular the congruence at height $r$ follows by testing just
the coefficients of $G_r$ with $w(\mathbf u)<k$ modulo $p^k$.
\end{proposition}
\begin{proof}
For $r=1$, both $\mathcal CF$ and $F$ lie in $\mathcal H_1$. If
$G_j\in\mathcal H_1$ and the height $j$ congruence holds, applying the
division assertion of Lemma~\ref{lem:az-classes} $k$ times gives
$G_j/p^k\in\mathcal H_{k+1}$. Hence
$G_{j+1}=\mathcal C(G_j/p^k)\in\mathcal H_1$ by $k+1\le p$.
Writing $G_r=\sum_{i\ge0}p^iP_i/D^{1+i}$ gives
$P=\sum_{i=0}^{k-1}p^iP_iD^{k-1-i}\in V_k$.
For a general subadditive weight the coefficients of $G_r$ on
$w(\mathbf u)<k$ suffice by induction on total degree. At each such
index the expansion of $P/D^k$ contains its own numerator coefficient
with multiplier one, and every other contributing numerator index
has smaller total degree and still lies in $V_k$.
\end{proof}

\subsection{Three base indices in every dimension}
Take $d\ge2$ and $\lambda\in\Zp$. In this subsection let
$S=\sum_{i=1}^d x_i$, $M=\prod_{i=1}^d x_i$, $D=1-S+\lambda M$,
$\mathbf 1=(1,\ldots,1)$ and $\mathbf e_1=(1,0,\ldots,0)$.
Let $Z_\lambda(\nnV)=[\xx^{\nnV}]D^{-1}$, with $d$ understood.

\begin{theorem}\label{th:az-tests}
Fix $p\ge5$ and $R\ge1$. The congruence
\[
 Z_\lambda(p^r\nnV)\equiv Z_\lambda(p^{r-1}\nnV)\pmod{p^{3r}}
 \qquad(1\le r\le R)
\]
holds for all $\nnV\in\N^d$ if and only if it holds for the three
base indices $\mathbf 1,\mathbf 1+\mathbf e_1,2\mathbf 1$
at each of these heights.
\end{theorem}
\begin{proof}
Use the weight
\[
 w(\mathbf u)=\sum_i u_i-(d-1)\min_i u_i
              =b+\sum_i(u_i-b),\qquad b=\min_i u_i .
\]
It is a maximum of linear functions, dominates every $u_i$ and is
one on the exponents of $x_i$ and $M$. Induct on $r$, using
Proposition~\ref{prop:az-bounded} with $k=3$. Whenever one index is
zero, the coefficient comes from $(1-\sum_{j\ne i}x_j)^{-1}$.
Its value is the multinomial coefficient with these remaining
indices. Its congruence follows from Theorem~\ref{th:general} with
one row of ones and row margin equal to the total. Thus $G_r$ and
$D^3G_r$ vanish modulo $p^3$ upon setting any variable to zero.

Every surviving monomial of the numerator in~\eqref{eq:az-residual}
has $b\ge1$ and $b+\sum_i(u_i-b)<3$. If $b=1$, at most one
exponent increases by one. If $b=2$, all exponents equal two.
Symmetry therefore gives
\begin{equation}\label{eq:az-abc}
 G_r\equiv\frac{M(A+BS+CM)}{D^3}\pmod{p^3}
 \qquad(A,B,C\in\Zp/p^3\Zp).
\end{equation}
At $\mathbf 1$ the coefficient is $A$. Once
$A=0$, the coefficient at $\mathbf 1+\mathbf e_1$ is $B$, and
after both vanish the coefficient at $2\mathbf 1$ is $C$. This
proves sufficiency at each height. Necessity follows by restriction.
\end{proof}

\subsection{An extra relation at a singular point}
An evaluation on the singular locus will replace the mixed test. It
will handle even the primes at which the diagonal tests lose rank.

\begin{lemma}\label{lem:az-node}
In Proposition~\ref{prop:az-bounded} assume $k\ge2$, $p\ge k+2$,
$d\le2k-1$, and that $\boldsymbol\tau\in(\Zp^\times)^d$ satisfies
$D(\boldsymbol\tau)=0$ and $\nabla D(\boldsymbol\tau)=0$. Then
the polynomial $P$ in~\eqref{eq:az-residual} satisfies
$P(\boldsymbol\tau)\equiv0\pmod{p^k}$.
\end{lemma}
\begin{proof}
For $r>1$, write $G_r=\mathcal CH$ with
$H=G_{r-1}/p^k\in\mathcal H_{k+1}$. For $r=1$ use $H=F$, written
as $D^k/D^{k+1}$, and subtract $F$ after the extraction.
The latter subtraction contributes $-D^{k-1}$ to $P$ and vanishes
at $\boldsymbol\tau$. In~\eqref{eq:az-exp} use $a=k+1$ and retain
$i+j\le k-1$. For $i\ge1$ the inequality $k+1+i\le pi$ gives
$\ell\le i$. All such terms have denominator exponent at most
$k-1$, hence contribute a multiple of $D$ to $P$. For $i=0$ we
have $\ell=1$ and only $j=k-1$ survives evaluation. We obtain
\[
 P(\boldsymbol\tau)\equiv
 p^{k-1} \mathcal C\big(P_0D^{p-k-1}E^{k-1}\big)(\boldsymbol\tau)
 \pmod{p^k}.
\]
This evaluation is performed on the polynomial numerator, so no
value of $1/D$ at the singular point is required.

Work in
$L=\Zp[u_1,\ldots,u_d]/(u_1^p,\ldots,u_d^p)$ with
$x_i=\tau_i(1+u_i)$. In $L$ every $x_i^p-\tau_i$ is in $pL$,
by the binomial theorem and $\tau_i^p\equiv\tau_i\bmod p$.
The vanishing of the constant and linear Taylor terms of $D$
at $\boldsymbol\tau$ gives $D(\xx^p)\in p^2L$, and
$D(\xx)$ has minimum total degree at least two in the $u_i$. Thus
the reduction of $E$ has no term of degree below $2p$. Indeed,
$D(\xx)^p$ has no such term and the corresponding low-degree
coefficients of $D(\xx^p)$ are divisible by $p^2$ before division
by $p$. This comparison is valid since $L$ is free over $\Zp$.
The reduction of $D^{p-k-1}E^{k-1}$ has minimum degree at least
\[
 2(p-k-1)+2p(k-1)=2k(p-1)-2>d(p-1),
\]
so it is zero in $L/pL$.

To relate this vanishing to coefficient extraction, the ring $L/pL$
is equally the quotient by $x_i^p-\bar\tau_i$ in the $x$ variables.
The two descriptions agree because the $\tau_i$ are units and
$(1+u_i)^p=1+u_i^p$ in characteristic $p$. In the basis
$\xx^{\mathbf v}$ with $0\le v_i<p$, the coefficient of the basis
vector $1$ in the image of any polynomial $J$ is exactly
$(\mathcal CJ)(\bar{\boldsymbol\tau})$ by division of the exponents
by $p$. Apply this to $J=P_0D^{p-k-1}E^{k-1}$ to finish.
\end{proof}

\begin{corollary}[Higher orders of vanishing]\label{cor:weighted-node}
Keep the assumptions of Lemma~\ref{lem:az-node} except for the
dimension bound. Assign positive integer weights $b_i$ to the
local coordinates $u_i$ at $\boldsymbol\tau$. Suppose every
monomial of $D(\tau_1(1+u_1),\ldots,\tau_d(1+u_d))$ has
weighted degree at least $m$ and
\[
 m\big(k(p-1)-1\big)>(p-1)\sum_i b_i .
\]
Then $P(\boldsymbol\tau)\equiv0\pmod{p^k}$. In particular,
for an ordinary order of vanishing at least $m\ge2$, this holds
whenever $d<mk-m/(p-1)$.
\end{corollary}
\begin{proof}
Use the same quotient $L$ as in Lemma~\ref{lem:az-node}.
The singularity assumption still gives $D(\xx^p)\in p^2L$.
In weighted degrees below $pm$, the other term $D(\xx)^p$
vanishes identically. Dividing the difference by $p$ therefore
gives $E$ of weighted order at least $pm$ modulo $p$.
The last surviving numerator has weighted order at least
\[
 m(p-k-1)+pm(k-1)=m\big(k(p-1)-1\big).
\]
Every basis monomial of $L/pL$ has weighted degree at most
$(p-1)\sum_i b_i$. The strict inequality forces the numerator
to vanish there, so the same extraction proves the claim.
Taking all $b_i=1$ proves the last assertion.
\end{proof}

\subsection{Proof for the Almkvist--Zudilin array}
\begin{proof}[Proof of Theorem~\ref{th:az}]
\emph{The diagonal input.}
By Straub's Example~3.9 and equation~(17) in~\cite{Straub},
\[
 Z(n\mathbf 1)=
 \sum_{j=0}^{\lfloor n/3\rfloor}
 (-3)^{n-3j}\binom n{3j}\binom{n+j}n\frac{(3j)!}{j!^3}
 =(-1)^n A_\delta(n)
\]
in the notation of Alinquant and Osburn~\cite[(1.1)]{AO}.
Their Theorem~1.2 supplies the diagonal congruence, since $p$ is odd.
For a second derivation, Gorodetsky~\cite[Proposition~3.3]{GorAZ}
gives
\[
 A_\delta(n)=\CT_{x,y,z}
 \left(\frac{(y-z+1)(-x+y+z)(x+z+1)(x+y-1)}{xyz}\right)^n .
\]
Homogenize the four linear forms by replacing $1$ by a fourth
variable and $-1$ by its negative. The product of the four $n$th
powers has degree $4n$, so extracting $x^ny^nz^n$ forces exponent
$n$ in the fourth variable. Theorem~\ref{th:general} with both
margins $n\mathbf 1$ gives the same congruence. In particular the
passage to all indices below uses only the known constant-term
identity and the rectangular theorem for its diagonal input.

\smallskip\noindent\emph{Recovering the mixed coefficients.}
Induct on $r$ as in Theorem~\ref{th:az-tests}, now using
$d=4$ and $\lambda=27$. We have~\eqref{eq:az-abc}, and the
diagonal input gives $[\xx^{m\mathbf1}]G_r=0$ modulo $p^3$ for
$m=1,2,3$. The first coefficient gives $A=0$.
For any $\mathbf u\in\N^4$ the negative binomial expansion gives
\begin{equation}\label{eq:az-dcube}
 [\xx^{\mathbf u}]D^{-3}
 =\sum_{j=0}^{\min_i u_i}
 \frac{(-27)^j(|\mathbf u|-3j+2)!}
      {2j!\prod_i(u_i-j)!}.
\end{equation}
Indeed the $j$ choices of $-27M$ leave $u_i-j$ choices of $x_i$,
and the total number of factors in the power of $S-27M$ is
$|\mathbf u|-3j$. The binomial coefficient of that power in
$(1-(S-27M))^{-3}$ supplies the two extra factorial factors.
With $A=0$, the two further diagonal equations are
\begin{align*}
 0&=240B+C,\\
 0&=51\,840B+279C \qquad\text{in }\Zp/p^3\Zp .
\end{align*}
In detail, the coefficients of $B$ are respectively
$4\cdot5!/2$ and
$4(9!/(2\cdot2!^3)-27\cdot6!/2)$.
Those of $C$ are $1$ and $6!/2-27\cdot3!/2$.
For example the coefficient of $B$ in the second equation uses
the four permutations of $\mathbf u=(1,2,2,2)$. In
\eqref{eq:az-dcube} only $j=0,1$ occur, producing
\[
 4\left(\frac{9!}{2\cdot 1!\cdot 2!^3}
 -27\frac{6!}{2\cdot 0!\cdot1!^3}\right)
 =4(22\,680-9\,720)=51\,840.
\]
The coefficient of $C$ uses $\mathbf u=(1,1,1,1)$, giving
$360-81=279$. Substituting $C=-240B$ in the second equation
gives $(51\,840-279\cdot240)B=-15\,120B=0$.
One cannot cancel this integer at every prime in the theorem,
since it is divisible by both $5$ and $7$.

The point $\boldsymbol\tau=\mathbf 1/3$ satisfies
$D(\boldsymbol\tau)=1-4/3+27/81=0$ and
$\partial D/\partial x_i(\boldsymbol\tau)=-1+27/27=0$.
Lemma~\ref{lem:az-node} applies with $k=3$. Since
$M(\boldsymbol\tau)=1/81$ is a unit, evaluation of the numerator
gives $(4/3)B+C/81=0$, hence $108B+C=0$.
Together with the first equation this gives $132B=0$.
Finally $\gcd(15\,120,132)=12$ is a unit for every $p\ge5$.
Explicitly, $15\,120=114\cdot132+72$,
$132=72+60$ and $72=60+12$, so
$12=2\cdot15\,120-229\cdot132$. Multiplying by $B$ and
inverting $12$ in $\Zp$ gives $B=0$, and then $C=-240B=0$
modulo $p^3$. This proves the induction step and
\eqref{eq:az-all}.
\end{proof}

The script \texttt{straub310.py} in the supplement checks the
numerical constants and compares coefficients in mixed directions
by a direct factorial expansion.

\section{The natural parameter in higher dimensions}\label{sec:remark311}
For $d\ge5$ write $\mathbf1=(1,\ldots,1)$ and retain the notation
\[
 Z_\lambda(\nnV)=[\xx^{\nnV}]
 \left(1-\sum_{i=1}^d x_i+\lambda\prod_{i=1}^d x_i\right)^{-1}.
\]
The prime and height witnessing failure may depend on $d$.
Straub~\cite[Remark~3.11]{Straub} asks about higher-dimensional
analogues with $\lambda=(d-1)^{d-1}$ and reports a finite search
also allowing other integer values of $\lambda$. The first
diagonal test gives an obstruction that applies to a class of
dimension-dependent parameters.

\begin{proposition}\label{prop:thin}
Let $P,Q\in\Z[X]$ with $P$ nonconstant and $Q(d)>0$ for all
sufficiently large positive integers $d$. Put $\lambda_d=P(d)^{Q(d)}$.
The dimensions $d$ in which
\[
 Z_{\lambda_d}(p\mathbf1)\equiv Z_{\lambda_d}(\mathbf1)
            \pmod{p^2}\qquad\text{for every prime }p\ge5
\]
form a set of natural density zero. In particular this holds for
$P(X)=Q(X)=X-1$.
\end{proposition}
\begin{proof}
For a fixed prime $p\ge5$ expand the rational function to obtain
\begin{equation}\label{eq:remarkdiag}
 Z_\lambda(p\mathbf1)=
 \sum_{j=0}^{p}(-\lambda)^j
     \frac{(d(p-j)+j)!}{j!\,(p-j)!^d},\qquad
 Z_\lambda(\mathbf1)=d!-\lambda .
\end{equation}
The term at $j=0$ is congruent to $d!$ modulo $p^3$ by the
one-row case of Theorem~\ref{th:general}. For $0<j<p$ the
denominator is prime to $p$, while the factorial in the numerator
has argument at least $d+p-1$. Hence for $d\ge p+1$ the
difference in~\eqref{eq:remarkdiag} is congruent to
$\lambda-\lambda^p$ modulo $p^2$. For $d\ge2p+1$ the same
conclusion holds modulo $p^3$.

Choose any sufficiently large prime $p$ so that the reduction of
$P P' Q$ is nonzero as a polynomial. There are at most
$B=\deg(PP'Q)$ classes $c$ modulo $p$ where its value vanishes.
We allow all $p$ lifts modulo $p^2$ of each of these classes.
On the others the required congruence forces
\[
  P(d)^{(p-1)Q(d)}\equiv1\pmod{p^2},
  \qquad\text{hence}\qquad P(d)^{p-1}\equiv1\pmod{p^2}.
\]
Indeed $P(d)^{p-1}=1+pu$ by Fermat's theorem, and $p\nmid Q(d)$.
For $d=c+pt$ the second condition becomes
\[
 P(c)^{p-1}+pt(p-1)P(c)^{p-2}P'(c)\equiv1\pmod{p^2}.
\]
Exactly one $t\bmod p$ works. Thus, apart from finitely many
initial dimensions, at most $(B+1)p$ classes modulo $p^2$ can
survive. The upper natural density is at most $(B+1)/p$ for
arbitrarily large primes, which proves the assertion.
\end{proof}

\begin{proposition}[Finite range for the parameter of Remark 3.11]\label{prop:sieve}
For every $5\le d\le10^7$ there is a prime $p\ge5$ for which the
first diagonal congruence already fails modulo $p^2$ at
$\lambda=(d-1)^{d-1}$.
\end{proposition}
\begin{proof}
Put $n=d-1$. For $5\le p\le n$ the preceding proof shows that
one can reject $d$ as soon as $p\nmid n$ and
$n^{p-1}\not\equiv1\bmod p^2$. The following finite computation
uses only integer residues. For each prime $5\le p\le149$ form
\[
 B_p=\{0\le t<p^2:p\nmid t,\ t^{p-1}\not\equiv1\bmod p^2\}.
\]
Mark $d$ if $d\ge p+1$ and $(d-1)\bmod p^2\in B_p$.
The program \texttt{remark311.py} implements this sieve, with an
independent check by direct iteration over the surviving residue
classes. For this second check the allowed residues of $n$ are
the multiples of $p$ and the numbers $a^p\bmod p^2$ for
$1\le a<p$. The latter lift $a$ by Fermat's theorem and satisfy
$(a^p)^{p-1}\equiv1\bmod p^2$ by the binomial theorem.
The uniqueness argument in Proposition~\ref{prop:thin} accounts
for every unit lift. The unmarked dimensions in the range are exactly $5,6,8$.
Evaluating~\eqref{eq:remarkdiag} at these dimensions gives
\[
\begin{array}{c|c|c}
 d & p & (Z_{\lambda_d}(p\mathbf1)-Z_{\lambda_d}(\mathbf1))\bmod p^2\\\hline
 5&7&14\\
 6&7&14\\
 8&11&66
\end{array}
\]
and this completes the finite verification.
\end{proof}

\subsection{Exclusion in every higher dimension}\label{sec:unbounded}
The first-height sieve becomes conclusive in combination with a
divisibility estimate at larger heights. Throughout this subsection
we consider the diagonal differences
\[
 \mathcal D_r= Z_\lambda(p^r\mathbf1)
                -Z_\lambda(p^{r-1}\mathbf1).
\]

\begin{lemma}[A small prime avoiding prescribed divisors]\label{lem:small-prime}
Let $B\ge10^7$ be real and $1\le T\le B^2$ an integer. There is a
prime $5\le p\le17\log B$ with $p\nmid T$, where $\log$ is natural.
\end{lemma}
\begin{proof}
Put $m=\lceil16\log B\rceil$, so $256\le m\le17\log B$.
Each $\binom mj$ divides $L_m=\operatorname{lcm}(1,\ldots,m)$.
Indeed its factorial valuation at a prime $\ell$ is a sum of
zeros and ones over the powers of $\ell$ up to $m$. The largest
binomial coefficient is at least $2^m/(m+1)$. In the factorization
of $L_m$, only primes at most $\sqrt m$ can occur more than once
and each contributes a power at most $m$. Thus
\[
 \log\prod_{\ell\le m,\ \ell\ {\rm prime}}\ell
 \ge m\log 2-\log(m+1)-\sqrt m\log m>m/4.
\]
For the last inequality use $\log2>2/3$,
$\log(m+1)/m<1/32$ and $\log m/\sqrt m<0.35$.
The two ratios decrease for $m\ge256$ and the displayed bounds
hold at $256$. The product is therefore larger than
$B^4>6T$. Some prime factor does not divide $6T$.
\end{proof}

\begin{theorem}[The natural parameter in Straub's Remark 3.11]\label{th:all-dim}
For every integer $d\ge5$, with $\lambda=(d-1)^{d-1}$, there exist
a prime $p\ge5$ and a height $r\ge1$ at which
\[
 Z_\lambda(p^r\mathbf1)\not\equiv
 Z_\lambda(p^{r-1}\mathbf1)\pmod{p^{2r}} .
\]
In particular the all-direction cubic supercongruence fails in
every such dimension.
\end{theorem}
\begin{proof}
Proposition~\ref{prop:sieve} covers $d\le10^7$. For $d>10^7$
write $D=d-1$, take $B=d$, $T=D$ in Lemma~\ref{lem:small-prime}
and choose the indicated prime. For any $n\ge0$, let $k$ be the
number of single-variable factors chosen for each coordinate in
the geometric expansion. This gives
\begin{align}
 Z_\lambda(n\mathbf1)
 &=\sum_{k=0}^n(-\lambda)^{n-k} A(n,k),\notag\\
 A(n,k)&=\frac{(n+Dk)!}{(n-k)!\,k!^d}
      =\binom{n+Dk}{dk}\frac{(dk)!}{k!^d}.\label{eq:az-many}
\end{align}
For $k>0$, the last multinomial counts ordered partitions into $d$
blocks of size $k$. Permuting the blocks acts freely, so $d!$
divides this count. It follows that
$Z_\lambda(n\mathbf1)\equiv(-\lambda)^n\bmod p^a$ for
$a=v_p(d!)$.

Take $r=\lfloor a/2\rfloor$. Indeed,
$a\ge\lfloor d/p\rfloor\ge\lfloor d/(17\log d)\rfloor\ge2$
since $d/\log d$ increases for $d>10^7$. This gives $r\ge1$
and $2r\le a$. If
$p^{2r}\mid\mathcal D_r$, then
$p^{2r}\mid(-\lambda)^{p^r}-(-\lambda)^{p^{r-1}}$.
For a unit $u$ and odd $p$, raising $u^{p-1}$ to the $p$th
power increases the valuation of its difference from one by
exactly one, by the binomial expansion. As $p\nmid D$, raising
$D^{p-1}$ to the power $D$ leaves that valuation unchanged.
We obtain
\[
 2r\le r-1+v_p(\lambda^{p-1}-1)
       =r-1+v_p(D^{p-1}-1).
\]
Thus $p^{r+1}\le D^{p-1}-1<d^{p-1}$. Since
$a+1\ge d/p$ and $r+1\ge(a+1)/2$, taking logarithms gives
$(d/(2p))\log p<(p-1)\log d$. As $\log p>1$, this would imply
\[
 d<2p^2\log d\le 578(\log d)^3.
\]
This fails already at $10^7$ since $\log(10^7)<17$, and
$d/(\log d)^3$ is increasing throughout the remaining range.
This contradiction proves the theorem.
\end{proof}

\appendix
\section{Worked examples and independent computations}\label{sec:tests}

The finite sieve for Proposition~\ref{prop:sieve} enters the
proof of Theorem~\ref{th:all-dim}. The checks below test the indexing,
signs and valuations of the other results by independent integer
arithmetic.

\subsection{Unequal margins}
Take
\[
 A=\begin{pmatrix}1&-1&1\\1&1&-1\end{pmatrix},\qquad
 \aaV=(3,4),\qquad \bbV=(1,1,5).
\]
Here $v_5(3!\,4!)=0$ whereas $v_5(1!\,1!\,5!)=1$. At scale $5^r$
the quotient of the products of margin factorials still has
valuation $-1$. Indeed, for any $m\ge0$,
\[
 v_5((5^rm)!)=m(1+5+\cdots+5^{r-1})+v_5(m!)
\]
by Legendre's formula. The terms proportional to the margins cancel
between rows and columns because the totals agree. Thus a bound
on the column weight would lose a power of five when transferred
to the row weight by this quotient.

For a direct evaluation put $D=y-z$ and $q\ge1$. Then
\[
 (x-y+z)^{3q}(x+y-z)^{4q}
 =(x^2-D^2)^{3q}(x+D)^q.
\]
Choosing $i$ copies of $x^2$ requires $q-2i$ copies of $x$ in the
last factor. The power of $D$ is $2(3q-i)+2i=6q$. Its coefficient
of $y^qz^{5q}$ is $(-1)^{5q}\binom{6q}q$, and the other sign is
$(-1)^{3q-i}$. Hence
\begin{equation}\label{eq:unequal}
 C_A(q\aaV,q\bbV)
   =\binom{6q}q\sum_{i=0}^{\lfloor q/2\rfloor}
     (-1)^i\binom{3q}i\binom q{2i}.
\end{equation}
At $q=1$ the answer is $6$. At $q=5$ the sum is
$1-15\cdot10+105\cdot5=376$, giving $142\,506\cdot376=53\,582\,256$.
Modulo $625$ this equals $381$, so the first difference is
$381-6=3\cdot125$ modulo $625$. For the next step work modulo
$5^7=78\,125$. At $q=25$ the binomial and the sum of thirteen
terms in~\eqref{eq:unequal} reduce to $64\,381$ and $47\,251$.
Their product is $35\,381$ modulo $78\,125$, while the preceding
coefficient reduces to $66\,631$. Their difference is congruent
to $46\,875=3\cdot25^3$. Thus for $q=5,25$ we have
\[
 \frac{C_A(q\aaV,q\bbV)-C_A((q/5)\aaV,(q/5)\bbV)}{q^3}
 \equiv3\pmod5 .
\]
Thus the differences have valuations three and six, respectively.

\subsection{Two evaluations of the rational coefficients}
Expanding~\eqref{eq:G} as the geometric series with ratio
$x+y+z-4xyz$ gives
\begin{equation}\label{eq:indep}
 G(a,b,c)=\sum_{k=0}^{\min(a,b,c)}(-4)^k
 \frac{(a+b+c-2k)!}{k!\,(a-k)!\,(b-k)!\,(c-k)!}.
\end{equation}
Indeed a term with $k$ copies of $-4xyz$ needs $a-k,b-k,c-k$
additional copies of $x,y,z$, respectively. The sum of these four
multiplicities is $a+b+c-2k$. A second computation follows from
multiplying~\eqref{eq:G} by its denominator. With $G(0,0,0)=1$ and
$G$ zero whenever one index is negative, every other nonnegative
triple satisfies
\begin{align*}
 G(a,b,c)={}&G(a-1,b,c)+G(a,b-1,c)+G(a,b,c-1)\\
            &-4G(a-1,b-1,c-1).
\end{align*}
These evaluations agree for all $16^3=4\,096$ triples in
$\{0,\ldots,15\}^3$.

The modular calculation sets $m=p^{3r}$ and stores
$e(i)=\vp(i!)$ and $u(i)=i!/p^{e(i)}\pmod m$. The recursions are
\[
 e(0)=0,\quad u(0)=1,\qquad
 e(i)=\lfloor i/p\rfloor+e(\lfloor i/p\rfloor),\quad
 u(i)\equiv u(i-1)\frac{i}{p^{\vp(i)}}\pmod m
 \quad(i\ge1).
\]
For $\ell=a+b+c-2k$ put
$E=e(\ell)-e(k)-e(a-k)-e(b-k)-e(c-k)$. The multinomial
coefficient in~\eqref{eq:indep} is an integer, so $E\ge0$.
The summand is zero modulo $m$ if $E\ge3r$. Otherwise its residue is
\[
 (-4)^kp^E u(\ell)
       \big(u(k)u(a-k)u(b-k)u(c-k)\big)^{-1}\pmod m .
\]
Only units are inverted. At $p=5$, $r=1$ this procedure agrees with
the recurrence modulo $125$ on the $10^3$ triples of
$\{0,\ldots,9\}^3$.

\subsection{Table and sign checks}
For the matrix $S$ of Section~\ref{sec:mac}, the sign of a table
is $(-1)^{\sum_{i\ne j}t_{ij}}$. Enumerating its tables with equal
margins $p^r\nnV$ in the three cases below permits one to check
each part of~\eqref{eq:decomp} separately. The first three count
columns partition the tables. The last column groups the
rectangular tables by their exterior entries and rectangle.
\begin{center}
\small
\begin{tabular}{@{}ccrrrr@{}}
\toprule
$(p,r)$ & $\nnV$ & Divisible & Three active\strut & Rectangular & Fibers\\
\midrule
$(5,2)$ & $(1,1,1)$ & $231$ & $56\,505$ & $5\,040$ & $639$\\
$(5,2)$ & $(1,1,2)$ & $301$ & $75\,170$ & $6\,780$ & $769$\\
$(7,1)$ & $(1,2,3)$ & $12$  & $2\,112$  & $180$    & $28$\\
\bottomrule
\end{tabular}
\end{center}
Here \emph{three active} means three active rows or columns in a
primitive table. The two rows with $r=2$ have $9$ and $13$ fibers,
respectively, with $d=2$. The others have $d=1$.

For all $2^9=512$ sign matrices of order three, let $w\in\mathbb F_2^9$
indicate the negative entries and let $z\in\mathbb F_2^9$ record
the parities of the table cells in the same order. If $f(z)$ is
the sum of the unsigned weights with parity vector $z$, the
coefficient for sign pattern $w$ is
\[
 \sum_{z\in\mathbb F_2^9}(-1)^{w\cdot z}f(z).
\]
For each coordinate the two values of $w_j$ require the sum and the
difference, respectively, of the contributions with $z_j=0$ and
$z_j=1$. Performing these two operations successively in all nine
coordinates is the Walsh--Hadamard transform. It gives every sign
pattern at once. The calculation uses $20$ choices of prime, height
and common margin.

For rectangular and symmetric matrices a separate calculation
multiplies the linear forms one at a time. If the current
coefficient function is $f$, multiplication by row $i$ replaces
it by
\[
 f_{\rm new}(\bbV)=\sum_{j=1}^v\alpha_{ij}f(\bbV-\boldsymbol e_j)
\]
with $\boldsymbol e_j$ the standard basis vectors and negative
indices contributing zero. The rectangular tests use all $3^6=729$
matrices of size $2\times3$. Per matrix there are six prime and
height choices at row margin $(1,1)$ and three at $(1,2)$.
The respective numbers of column margins are $\binom42=6$
and $\binom52=10$. This gives $729(6\cdot6+3\cdot10)=48\,114$
comparisons, including $25\,476$ with at least one nonzero
coefficient. For symmetric matrices of order three with constant
diagonal, four entries are free, giving $3^4=81$ choices. Three
directions and five pairs $(p,r)$ give $1\,215$ comparisons.
Equality of the valuation with the asserted bound occurs in $317$.

\subsection{Reproduction and counts}
The table lists the individual checks. Datasets may overlap. In
$1\,512$ of the $9\,144$ tests of Lemma~\ref{lem:fiber}, the minimum
$m_*$ exceeds $\vp(MN)$, testing the normalization in~\eqref{eq:local}.
\begin{center}
\small
\begin{tabular}{@{}p{.78\linewidth}r@{}}
\toprule
Check & Cases\\
\midrule
Congruences for $G$ by exact evaluation of~\eqref{eq:indep} & $1\,304$\\
Congruences for $G$ using factorial units modulo $p^{3r}$ & $4\,072$\\
Contingency tables classified in the three examples & $146\,331$\\
Rectangular fibers from these tables & $1\,436$\\
Auxiliary binomial sums for $p\ge5$ & $1\,432$\\
Lemma~\ref{lem:fiber} with both signs and $p\in\{2,3,5,7\}$ & $9\,144$\\
Congruences for all $512$ sign matrices of order three & $10\,240$\\
Congruences for all $729$ matrices of size $2\times3$ & $48\,114$\\
Comparisons for six further matrices & $819$\\
Symmetric matrices with constant diagonal at $2,3$ & $1\,215$\\
\bottomrule
\end{tabular}
\end{center}
The two grids for $G$ use the symmetry in $a,b,c$. For each
pair $(p,r)$ the base triples run through $0\le a\le b\le c\le L$,
giving $\binom{L+3}{3}$ triples. The entries in the next table
are the respective limits $L$. A dash means that the pair is
absent from that computation.

\begin{center}
\small
\begin{tabular}{@{}ccrr@{}}
\toprule
$p$ & $r$ & Exact expansion & Modular expansion\\
\midrule
$5$ & $1$ & $9$ & $18$\\
    & $2$ & $7$ & $10$\\
    & $3$ & $3$ & $4$\\
    & $4$ & $1$ & $2$\\
$7$ & $1$ & $9$ & $18$\\
    & $2$ & $5$ & $7$\\
    & $3$ & $2$ & $3$\\
$11$& $1$ & $9$ & $12$\\
    & $2$ & $2$ & $4$\\
$13$& $1$ & $9$ & $10$\\
$17$& $1$ & $7$ & $8$\\
$19$& $1$ & $6$ & ---\\
\bottomrule
\end{tabular}
\end{center}
For example, at $p=5$, $r=1$, the counts are
$\binom{12}3=220$ and $\binom{21}3=1\,330$. At $p=5$, $r=4$,
the two scales are $625$ and $125$, even though the base triples
have entries at most one or two.

The reference computations used integer arithmetic on a CPU.
To repeat all five calculations and compare them with the supplied
outputs, run the following command in the
\texttt{reproducibility} directory.
\begin{center}
\texttt{python -B reproduce.py}
\end{center}

\subsection{Checks for the extensions}
For Theorem~\ref{th:untwisted}, run
\texttt{python3 -B III\_check.py} with assertions enabled.
At each step the script lifts $u_*$ by trying both possibilities
for its next binary digit in the equation $1+u+R(u)=0$.
It obtains $\rho\equiv2015396745383922188\pmod{2^{64}}$.
It tests $384$ choices of two-row margins and heights through
six by binomial sums, and $920$ comparisons on five three-row
matrices through height four by direct multiplication. At the
two-by-two unit margins, replacing $\rho$ by $4$ first fails the
stronger binary bound at height four, with valuation nine.
These are finite checks of the proof.

The program \texttt{check\_extensions.py} in the directory
\texttt{additions} checks the weighted bound by direct expansion.
It evaluates the finite normalized reciprocal-square sums, compares
the first lost digit on isolated rectangles and tests the criterion
for using the same matrix at both scales. It also computes
generalized Franel numbers independently by modular powering of
integer binomial coefficients, including the two sides of the
binary threshold. Its accompanying text file gives the ranges
and counts.

For the initial sums of Theorem~\ref{th:franel-three}, the script
\texttt{franel\_boundary.py} in \texttt{new\_checks} computes
the four rows using exact rational arithmetic. Its additional
$1\,224$ exponent comparisons and six threshold evaluations
are consistency checks. The proofs for arbitrary $q,d,e$ use only
the four rows, which require binomial coefficients through row $63$.

The finite search for Proposition~\ref{prop:sieve} is implemented in
\texttt{additions/remark311.py}. The choices of primes and the
remaining direct evaluations are specified in that proof.

\section*{Code and reproducibility}

The version-specific computational supplement, including all twelve
English manuscripts (PDF and LaTeX source), executable scripts, input
data and recorded outputs, is archived on Zenodo at
\doi{10.5281/zenodo.25705791}. The complete source-to-file correspondence for this
article is listed under \texttt{P04} in
\texttt{ScriptMap.csv}. Extract the earlier computational programs from
\path{Archive/Five_Papers_R14_Programs_EN.zip} and enter
\path{III_Straub_Transitions_EN}.
Selected files in that directory are
\path{additions/straub310.py},
\path{additions/remark311.py},
\path{new_checks/franel_boundary.py}.
Additional entry points are \path{Verification/III_check.py}.
Run with assertions enabled, following the corresponding README files.
The recorded computations have the ranges and roles specified in the
text. They do not certify every proof or settle unrestricted conjectures.

The supplementary archive
\texttt{Five\_Papers\_R14\_Programs\_EN.zip} contains the
directory \texttt{III\_Straub\_Transitions\_EN}. Its subdirectories
\texttt{reproducibility}, \texttt{additions} and \texttt{new\_checks}
contain the programs described in Appendix~\ref{sec:tests}.
For the binary root and small rectangles use
\texttt{Verification/III\_check.py} with assertions enabled.
The finite sieve is part of the proof of Theorem~\ref{th:all-dim}.
The sample tables in the appendix check the calculations in finite
ranges.

\section*{Provenance}
This manuscript is part of a series on periods, congruences and
arithmetic obstructions. OpenAI ChatGPT and Codex assisted with
mathematical drafting, literature comparisons, computational
checks and the reorganization of the proofs. The accompanying
review records which checks were performed. No formal verification
or independent review of every proof is claimed.


\begin{thebibliography}{99}\raggedright

\bibitem{AG} R.~Askey and G.~Gasper,
\emph{Convolution structures for Laguerre polynomials},
J. Analyse Math. \textbf{31} (1977), 48--68.
\doi{10.1007/BF02813297}.

\bibitem{GRZ} J.~Gillis, B.~Reznick and D.~Zeilberger,
\emph{On elementary methods in positivity theory},
SIAM J. Math. Anal. \textbf{14} (1983), 396--398.
\doi{10.1137/0514031}.

\bibitem{Straub} A.~Straub,
\emph{Multivariate Ap\'ery numbers and supercongruences of rational functions},
Algebra Number Theory \textbf{8} (2014), 1985--2008.
\doi{10.2140/ant.2014.8.1985}.

\bibitem{Wiesner} F.~Wiesner,
\emph{$p$-adic valuation of some generalized Franel numbers},
MathOverflow, Question 496222, June 15, 2025.
\url{https://mathoverflow.net/q/496222}.

\bibitem{Eriksson} L.~Eriksson,
\emph{The multivariate Almkvist Zudilin supercongruence},
AIRR.SCIENCE, working paper, version~1, December 22, 2026.
\url{https://airr.science/papers/ARR-2026-5JHK5VZM429YA9RA/}.

\bibitem{PMGL} S.~Pineda Montoya,
\emph{Higher Gessel--Lucas congruences and logarithmic columns
for the fifteen sporadic Ap\'ery-like sequences}, arXiv:2612.16252
(2026). \url{https://arxiv.org/abs/2612.16252}.

\bibitem{Mac} P.~A.~MacMahon,
\emph{Combinatory Analysis}, vol.~I, Cambridge University Press, 1915.

\bibitem{AO} B.~Alinquant and R.~Osburn,
\emph{On sporadic sequences},
Monatsh. Math. \textbf{205} (2024), 217--234.
\doi{10.1007/s00605-024-01994-8}.

\bibitem{GorAZ} O.~Gorodetsky,
\emph{New representations for all sporadic Ap\'ery-like sequences, with applications to congruences},
Exp. Math. \textbf{32} (2023), 641--656.
\doi{10.1080/10586458.2021.1982080}.

\bibitem{Gessel} I.~M.~Gessel,
\emph{Some congruences for generalized Euler numbers},
Canad. J. Math. \textbf{35} (1983), 687--709.
\doi{10.4153/CJM-1983-039-5}.

\bibitem{Calkin19} N.~J. Calkin,
\emph{Factors of sums of powers of binomial coefficients},
Acta Arith. \textbf{86} (1998), 17--26.
\doi{10.4064/aa-86-1-17-26}.

\bibitem{Genbox} Genbox,
\emph{Refutation of the generalized Franel valuation conjectures},
Left to Solve, November 28, 2026.
\url{https://lefttosolve.com/p/mo-496222}.

\bibitem{Ciphore} Ciphore,
\emph{mo-496222.R1}, reduction of MathOverflow Question 496222,
Left to Solve, clause H2, pull request 112685, merged
December 10, 2026. \url{https://lefttosolve.com/p/mo-496222}.
\url{https://github.com/lefttosolve2/open-math-agents/pull/112685}.

\end{thebibliography}
\end{document}